\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,array}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{maintheorem}{Theorem}

\numberwithin{equation}{section}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\hol}{\operatorname{hol}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\Fl}{\mathbb{F}_{\ell}}

\title[Perpendicular billiards at prime denominator]{Complete periodicity of perpendicular billiards in rational triangles of prime denominator}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}

\begin{document}

\begin{abstract}
Let $\Delta$ be a triangle with angles $\pi a_i/N$, $\gcd(a_0, a_1, a_2) = 1$, and $N$ odd. The directions perpendicular to
the sides of $\Delta$ form one orbit under the reflection group, and a companion note showed that this direction class is
completely periodic whenever it has no \emph{swapped pair}: two vertex-to-vertex billiard paths, each the reverse of
the other, that meet no side at a right angle. Let $p$ be the number of swapped pairs. We prove that \textbf{when $N$ is prime there are no swapped pairs}, so
the class is completely periodic and every regular orbit in it meets a side at a right angle. This answers the
note's conjecture at prime $N$ and proves Boshernitzan's Conjecture~2.2(b) for every rational triangle with prime
denominator placed with a side horizontal. The proof has two halves: a residue modulo $1 - \zeta_N$ rules out paths between
distinct vertices (at an odd prime power $\ell^k$ it forces $\ell$ to divide the third angle's numerator), and at prime $N$, where the first homology is one-dimensional over $\mathbb{Q}(\zeta_N)$, a closed
path is homologous to its mirror image, which an orientation-reversing involution forbids unless they coincide.

At composite odd $N$ swapped pairs exist, but if no signed sum of their lengths vanishes, every regular orbit of the
class still meets a side at a right angle; so $p \leq 1$ never breaks complete periodicity at odd $N$, unlike at even $N$.
This criterion applies with $p$ unbounded: the triangles $(3, 6m + 2, 12m + 4)$ and $(3, 6m + 1, 12m + 5)$ have exactly $p = m$,
with independent lengths for all practical $m$ (computer-assisted). And it is sharp: on four explicit intervals of
triangles a pair of mirror-image cylinders meets no side at a right angle (computer-assisted).
\end{abstract}

\maketitle

\section{Introduction}\label{sec:1}

A billiard path in a polygon that meets a side at a right angle retraces itself, and in a rational polygon every
regular path leaving a side at a right angle is periodic \cite[Proposition 1.8]{Bos92}, \cite[\S 5]{VGS92}. In a
companion note \cite{SPO} we studied, for a rational triangle $\Delta$ with angles $\pi a_0/N$, $\pi a_1/N$, $\pi a_2/N$
($\gcd(a_0, a_1, a_2) = 1$), the \emph{perpendicular class}: the directions perpendicular to the sides together with their
images under the group generated by the reflections in the sides. When $N$ is odd it is a single class $C$ of $2N$
oriented directions, and every side is perpendicular to one of them.

A \emph{slot} is a vertex together with a direction of $C$ pointing into its angle, and its \emph{prong} is the billiard
path leaving the vertex in that direction, followed to the next vertex (if it reaches one). A \emph{swapped pair} is a pair of distinct prongs,
each the reverse of the other, that meet no side at a right angle; $p$ is their number. The note proved \cite[Theorem
7.8]{SPO} that \emph{$p = 0$ implies that $C$ is completely periodic}: every regular billiard path with direction in $C$ is
periodic. It also showed, by exact computation, that the converse fails at odd $N$, and conjectured \cite[Conjecture 8.4]{SPO}:

\begin{conjecture}[{\cite[Conjecture 8.4]{SPO}}]\label{conj:84}
If $N$ is odd and $p \geq 1$, then $\gcd(a_i, N) \geq 3$ for some $i$.
\end{conjecture}

The conjecture has content at composite $N$ with every $\gcd(a_i, N) = 1$, and at prime $N$, where it predicts that
swapped pairs never occur. We prove it at prime $N$.

\begin{maintheorem}[Theorem~\ref{thm:A}]\label{mthm:A}
Let $N$ be an odd prime. Then $p = 0$. Hence the perpendicular class is completely periodic, every regular billiard
path with direction in it meets a side at a right angle, and Boshernitzan's Conjecture~2.2(b) \cite{Bos92} holds for
$\Delta$ placed with a side horizontal.
\end{maintheorem}

Boshernitzan's Conjecture~2.2(b) asserts, for a rational triangle with odd least common denominator $d$ (here $d = N$), that every regular
orbit in a direction that is an odd multiple of $\pi/2d$ is periodic; with a side horizontal this set is the class $C$
\cite[Corollary 7.9, Remark 7.10]{SPO}. It was verified by computer for $d \leq 16$ \cite{Bos92} and, by an exhaustive
search, up to $d = 189$ \cite{DR22}. Delecroix \cite{Del22} asked whether, when such a direction is completely periodic,
every saddle connection crosses a side perpendicular to it; by the dictionary of \cite[Lemma 7.5]{SPO} that is $p = 0$,
so Theorem~\ref{mthm:A} answers his question affirmatively at prime $N$. Figure~\ref{fig:cases} shows the
dichotomy.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig1.pdf}
\caption{(a) In $(3, 4, 6)$, $N = 13$, the prong leaving $V_0$ reflects twice and then meets the side $V_2V_0$ at a right
angle (marked), after which it retraces itself back to $V_0$; at prime $N$ every prong does this (Theorem~\ref{mthm:A}).
(b) In $(3, 4, 8)$, $N = 15$, the prong leaving $V_2$ reaches $V_1$ after two reflections, in the two sides at $V_0$, meeting
no side at a right angle; with its reverse it is a swapped pair \cite[Proposition 8.1]{SPO}.}\label{fig:cases}
\end{figure}

The proof has two halves, and they use primality differently. A prong between two \emph{distinct} vertices is ruled out
by a residue: $2i$ times the holonomy of a relative cycle, divided by $\zeta_N - 1$ and reduced modulo the prime above $\ell$,
remembers the numerator of the angle opposite its endpoints, up to sign, modulo $\ell$, and a perpendicular reflection forces it to vanish. This works
at every odd prime power $N = \ell^k$ and shows that a two-vertex prong forces $\ell \mid a_v$ at the third vertex
(Proposition~\ref{prop:2vx}). A prong from a vertex to \emph{itself} is a closed curve on the unfolded surface; at prime $N$
the first homology is a one-dimensional $\mathbb{Q}(\zeta_N)$-vector space, so holonomy is injective on it and the prong is
homologous to the reverse of its image under the involution $\iota$ that reverses the direction; and an orientation-reversing map fixing
the base point cannot exchange two distinct homologous loops there (Proposition~\ref{prop:loop}). Neither half needs a
computer, and neither uses a lattice property: the infinitely many rational triangles that Mirzakhani and Wright show to
have unfoldings with a dense $\mathrm{GL}(2, \mathbb{R})$-orbit are built with prime denominator \cite[Theorem 1.4]{MW18}. On the regular polyhedra, which are lattice
surfaces, a congruence of the same kind and symmetry arguments in the spirit of the second half exclude geodesics from a
vertex to itself \cite{DDTY17}, \cite{Fuc16}, \cite[Proposition 5.1]{AAH22}, \cite{Tro23}. (The clause of Theorem~\ref{mthm:A} on regular paths is Theorem~\ref{mthm:B} below with $p = 0$.)

At composite odd $N$ swapped pairs do occur, and complete periodicity is then not automatic. But one pair cannot break
it, and several can do so only through a coincidence among their lengths:

\begin{maintheorem}[Theorem~\ref{thm:B}]\label{mthm:B}
Let $N$ be odd and let $\lambda_1, \ldots, \lambda_p$ be the lengths of the swapped pairs of the perpendicular class. If
$\sum_i \varepsilon_i \lambda_i \neq 0$ for every $\varepsilon \in \{-1, 0, 1\}^p \setminus \{0\}$, then every regular billiard path with
direction in the class meets a side at a right angle; the class is then completely periodic, and Conjecture~2.2(b) holds for
$\Delta$ placed with a side horizontal. In particular this holds whenever $p \leq 1$.
\end{maintheorem}

At even $N$ the statement is false: the triangle $(7, 8, 15)$ has a perpendicular class with $p = 1$ and a minimal
component (\cite{DR22}, \cite[\S 9]{SPO}). The proof (\S\ref{sec:5}) is a balance of lengths around a region of the surface
none of whose leaves meets a side at a right angle.

Theorem~\ref{mthm:B} has content beyond $p \leq 1$ only if several swapped pairs with independent lengths occur, and the swapped prongs
of the note's families \cite[Propositions 8.1, 8.2]{SPO} make $p$ unbounded. We show the criterion applies to them:

\begin{maintheorem}[Theorem~\ref{thm:C}]\label{mthm:C}
For every $m \geq 1$ the triangles $(3, 6m + 2, 12m + 4)$ and $(3, 6m + 1, 12m + 5)$, with $N = 18m + 9$, have exactly
$p = m$, and the lengths of their swapped pairs are $R\cos(kA/2)$, $k = 1, 3, \ldots, 2m - 1$, $A = \pi/(6m+3)$, for a constant
$R > 0$. If $m \leq \varphi(6m + 3)/2$ --- in particular for every $m < 18\,591\,072$, the first $m$ where this fails --- every regular billiard path with
direction in the perpendicular class meets a side at a right angle.
\end{maintheorem}

The lower bound $p \geq m$ is \cite[Proposition 8.2]{SPO}; the note left the upper bound open \cite[Remark 8.3]{SPO}. The
upper bound is computer-assisted: interval certificates, uniform in $m$ for $m \geq 100$, and a rigorous finite check below
(\S\ref{sec:6.3}, Appendix~\ref{app:B}). The length law holds on every band of a general family of swapped prongs
(Proposition~\ref{prop:cos}), so Theorem~\ref{mthm:B} applies at any point of such a band whose swapped pairs are all band
prongs, provided $m \leq \varphi(n)/2$ (Corollary~\ref{cor:bandB}); what Theorem~\ref{mthm:C} adds is that, on these two lines, they are.

Finally, the conclusion of Theorem~\ref{mthm:B} is genuinely stronger than complete periodicity, and its hypothesis cannot be
dropped:

\begin{maintheorem}[Theorem~\ref{thm:D}]\label{mthm:D}
There are four explicit pairs $(n, J)$, $J \subset \mathbb{R}$ an interval and $n = 9, 15, 15, 27$, such that every rational triangle with
angles $(\pi/n, B, \pi - \pi/n - B)$, $N$ odd and $B n/\pi \in J$ has, in its perpendicular class, a pair of cylinders, each the
mirror image of the other, whose leaves meet no side at a right angle.
\end{maintheorem}

At the thirteen such triangles where we computed the whole decomposition the class is completely periodic (\S\ref{sec:8}),
so these are completely periodic classes in which a regular orbit misses every perpendicular collision.
Theorem~\ref{mthm:D} is computer-assisted (a certificate in ball arithmetic, Appendix~\ref{app:C}).

\subsection*{Scope} Prime $N$ is a natural arithmetic class, as prime denominators are for right triangles, but it is
not a large one: among primitive triangles with odd $N \leq X$ its share decays like $1/\log X$ ($31\%$ at $X = 1001$). The
composite class where Conjecture~\ref{conj:84} has content (every $\gcd(a_i, N) = 1$) is about as large ($30\%$ at $X = 1001$),
and no swapped pair has been found there in $2\,288$ triangles (\S\ref{sec:8}); \S\ref{sec:7} explains why the proof does not
extend there (the two-vertex half does extend to prime powers, but the loop half does not, and at $N$ with two prime factors
neither does).

\subsection*{Organisation} \S\ref{sec:2} recalls the setting from \cite{SPO}. \S\ref{sec:3} proves the two-vertex half,
\S\ref{sec:4} the loop half and Theorem~\ref{mthm:A}, \S\ref{sec:5} Theorem~\ref{mthm:B}. \S\ref{sec:6} is about sharpness: the
bands, the length law, Theorem~\ref{mthm:C} and Theorem~\ref{mthm:D}. \S\ref{sec:7} records where the arguments stop,
\S\ref{sec:8} the computations, \S\ref{sec:9} open problems. The appendices hold the casework: the development of the bands
(Appendix~\ref{app:A}) and the two certificates (Appendices~\ref{app:B}, \ref{app:C}).

\section{Setting}\label{sec:2}

We use the setting of \cite[\S\S 2, 7]{SPO}, and recall what is needed. Table~\ref{tab:notation} collects the notation. $\Delta$ has vertices $V_0, V_1, V_2$, angle
$\pi a_i/N$ at $V_i$, $\gcd(a_0, a_1, a_2) = 1$ and $N = a_0 + a_1 + a_2$; from \S\ref{sec:3} on, $N$ is odd. $D_N$ is the group
generated by the linear parts of the reflections in the sides, the dihedral group of order $2N$.

\textbf{The class.} With a side horizontal the side directions are the multiples of $\pi/N$ and their perpendiculars the odd
multiples of $\pi/2N$. When $N$ is odd these $2N$ oriented directions form one $D_N$-orbit $C$, on which $D_N$ acts freely,
and no side direction lies in $C$ \cite[\S 2]{SPO}. A \emph{slot} is a pair $(V, u)$, $V$ a vertex and $u \in C$ strictly inside
the angle at $V$; there are $N$ slots \cite[Lemma 4.1]{SPO}. The \emph{prong} of a slot is the billiard path leaving $V$
along $u$, followed until it first reaches a vertex. Write $s'$ for the number of prongs that never reach a vertex and $p$
for the number of swapped pairs (\S\ref{sec:1}). A prong that meets a side at a right angle retraces itself and returns to
its own vertex \cite[proof of Theorem 4.2, step (iii)]{SPO}. In particular a prong from $V_u$ to $V_w$, $w \neq u$, never meets a
side at a right angle, and is swapped with its reverse.

\textbf{The surface.} Let $X$ be the unfolding of $\Delta$: copies $(\Delta, g)$, $g \in D_N$, with $(x, g)$ glued to $(x, g r_j)$ for $x$
on side $j$, $r_j$ the reflection in the direction of side $j$. For $N$ odd it is a translation surface \cite[\S 7.1]{SPO}. We
mark every image of a vertex and write $\Sigma$ for the set of marked points; a marked point \emph{has type $i$} if it is an
image of $V_i$. The points of type $i$ are $\gcd(a_i, N)$ in number, with cone angle $2\pi a_i/\gcd(a_i, N)$. The side copies
cut $X$ into $2N$ triangles; they form a cell structure with $3N$ edges and vertex set $\Sigma$. Rotation $\rho$ by $2\pi/N$
acts on $X$ by $(x, g) \mapsto (x, \rho g)$, preserving types.

Fix $\omega \in C$ and let $F_\omega$ be the foliation of $X$ in direction $\omega$; the billiard paths with directions in $C$ are
the projections of its leaves. $C$ is \emph{completely periodic} if $F_\omega$ decomposes into cylinders. Let $\bar r \in D_N$ be the
reflection with $\bar r\omega = -\omega$ and $\iota(x, g) \coloneqq (x, \bar rg)$. Then $\iota$ is an orientation-reversing isometric involution
of $X$ with linear part $\bar r$, preserving $F_\omega$, types, and every marked point that is the only one of its type. At odd
$N$ its fixed set $\Fix(\iota)$ is a union of side copies perpendicular to $\omega$, the \emph{vertical arcs}, with their
endpoints \cite[Lemma 7.1]{SPO}. (The names follow \cite{SPO}, which draws $\omega$ horizontally, so that side copies
perpendicular to it are vertical.) Vertical arcs exist, for instance the copy $(\sigma, g)$ of a side $\sigma$ with $g$ carrying the inward
normal of $\sigma$ to $\omega$ \cite[\S 7.1]{SPO}.

\textbf{What the note proves.} We use four facts from \cite[\S 7]{SPO}, stated for odd $N$.
\begin{enumerate}
\tightlist
\item[(T)] \emph{Dichotomy} \cite[Lemma 7.2]{SPO}. A saddle connection $e$ of $F_\omega$ either satisfies $\iota(e) = e$ and meets
  $\Fix(\iota)$ exactly at its midpoint, on a vertical arc ($e$ is \emph{blocked}), or $\iota(e) \neq e$ ($e$ is \emph{swapped}). (These are \cite{SPO}'s types (2) and (3);
  its type (1), the \emph{horizontal arcs} --- side copies parallel to $\omega$ and fixed by $\iota$ --- exists only at even $N$.)
\item[(R)] \emph{Reversibility} \cite[Lemma 7.3, Corollary 7.4]{SPO}. Almost every point of a vertical arc lies on a closed
  leaf, and a saddle connection meeting the interior of a vertical arc has a cylinder on each side.
\item[(D)] \emph{Dictionary} \cite[Lemma 7.5]{SPO}. The saddle connections of $F_\omega$ are the lifts of the vertex-to-vertex
  billiard paths with directions in $C$. The two lifts of one path are exchanged by $\iota$, and coincide if and only
  if the path meets a side at a right angle. So the swapped saddle connections form exactly $p$ pairs $\{\gamma_i, \iota\gamma_i\}$.
\item[(P)] \cite[Proposition 7.6, Theorem 7.8]{SPO}. $C$ is completely periodic if and only if $s' = 0$, and every minimal
  component of $F_\omega$ has a swapped saddle connection on its boundary. In particular $p = 0$ implies complete
  periodicity.
\end{enumerate}

\textbf{Property $(\perp)$.} A cylinder of $F_\omega$ is \emph{invariant} if $\iota$ maps it to itself and \emph{free} otherwise. Let
$X^\circ \coloneqq X \setminus \Sigma$, $\cK$ the closure in $X^\circ$ of the union of the invariant cylinders, and $\cF \coloneqq X^\circ \setminus \cK$ the
\emph{free region}. We say $C$ has \emph{property $(\perp)$} if every regular billiard path with direction in $C$ meets a side at a
right angle (it is then periodic \cite[Proposition 1.8]{Bos92}, so $(\perp)$ implies complete periodicity). By Lemma~\ref{lem:inv}(e)
below, $(\perp)$ holds if and only if $\cF = \emptyset$.

\begin{remark}\label{lem:H}
If $N$ is odd, the perpendicular class contains no side direction \cite[\S 2]{SPO}. If $N$ is even, each of the two
perpendicular classes contains one (we use this only to say where oddness enters): for $N$ even a class is the set of integer direction indices (in units of $\pi/N$) of one
parity, and the side indices are $0$, $a_0$, $a_0 + a_1$; if all three had the same parity then $a_0, a_1$ and $a_2 = N - a_0 - a_1$
would all be even, contradicting $\gcd(a_0, a_1, a_2) = 1$. So both parities occur among the side directions.
\end{remark}

\begin{table}[!tp]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright}p{0.22\textwidth}>{\raggedright}p{0.53\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
symbol & meaning & where\tabularnewline
\midrule
$\Delta$, $V_i$, $a_i$, $N$ & the triangle, its vertices, angles $\pi a_i/N$, $N = a_0 + a_1 + a_2$ & \S\ref{sec:2}\tabularnewline
$D_N$, $\rho$ & the group of linear parts of the reflections in the sides; the rotation by $2\pi/N$ & \S\ref{sec:2}\tabularnewline
$C$, $\omega$ & the perpendicular class; a fixed direction in it & \S\ref{sec:2}\tabularnewline
slot, prong, swapped pair & vertex with a direction of $C$ into its angle; the path from it to the next vertex; two prongs, each the reverse of the other, meeting no side at a right angle & \S\ref{sec:1}, \S\ref{sec:2}\tabularnewline
$p$, $s'$ & number of swapped pairs; number of prongs that never reach a vertex & \S\ref{sec:2}\tabularnewline
$X$, $\Sigma$, type $i$ & the unfolding, its marked points, the marked points over $V_i$ & \S\ref{sec:2}\tabularnewline
$F_\omega$, $\iota$, $\bar r$, $\Fix(\iota)$ & the foliation in direction $\omega$; the flow-reversing involution, its linear part, its fixed set (the vertical arcs) & \S\ref{sec:2}\tabularnewline
blocked, swapped & a saddle connection with $\iota(e) = e$, or with $\iota(e) \neq e$ & \S\ref{sec:2}, (T)\tabularnewline
$X^\circ$, $\cK$, $\cF$ & $X \setminus \Sigma$; closure of the invariant cylinders; the free region $X^\circ \setminus \cK$ & \S\ref{sec:2}\tabularnewline
$({\perp})$ & every regular path in $C$ meets a side at a right angle & \S\ref{sec:2}\tabularnewline
$\zeta$, $z$, $\mathfrak{p}$, $\varepsilon$ & $e^{2\pi i/N}$, $e^{i\pi/N}$, the prime $(1 - \zeta)$, reduction modulo $\mathfrak{p}$ & \S\ref{sec:3}\tabularnewline
$\Lambda$, $\varrho$ & the group of holonomies of side copies; the residue $\varrho(w) = \varepsilon(2iw/(\zeta - 1))$ & \S\ref{sec:3}\tabularnewline
$\hol$ & the holonomy map on $H_1(X; \mathbb{Q})$ & Lemma~\ref{lem:hom}\tabularnewline
$\{\gamma_i, \iota\gamma_i\}$, $\lambda_i$ & the $i$th pair of swapped connections, its length & Thm~\ref{thm:B}\tabularnewline
$W$, $l_i$, $r_i$ & a component of $\cF$; members of the $i$th pair on its frontier with $W$ on their left, right & proof of Thm~\ref{thm:B}\tabularnewline
$q$, $m$, $n$, $A$, $\beta$, $d$ & band parameters: $n = q(2m + 1)$, $A = \pi/n$, $\beta = \pi/q$, $d = 4m + 2$ & \S\ref{sec:6.1}\tabularnewline
$t$, $\Gamma$, $S_{q,m}$ & angle $(K + t)A$ at $V_1$; the angle at $V_2$; the strip & \S\ref{sec:6.1}\tabularnewline
$t_{\mathrm{up}}$, $\mathcal{B}_{q,m}$ & the root of \eqref{eq:star}; the band $0 < t < t_{\mathrm{up}}$ & Prop.~\ref{prop:band}\tabularnewline
$W_{q,m,j}$, $\psi_j$, $\lambda_j$ & the band words, their directions, their lengths & Props.~\ref{prop:band}, \ref{prop:cos}\tabularnewline
star & a fan of copies of $\Delta$ about an image of $V_0$ & \S\ref{sec:6.1}\tabularnewline
\bottomrule
\end{tabular}
\caption{Notation used throughout. A few letters are also reused locally, with the meaning fixed where they appear:
$h$ (a holonomy, \S\ref{sec:3}; $(q - 1)/2$, \S\ref{sec:6.1}), $t$ (a direction index, \S\ref{sec:3}), $K$ (the integer $(n - 2m - 3)/2$,
\S\ref{sec:6.1}), $P$ (marked points $P_u$, \S\S\ref{sec:3}--\ref{sec:4}; with $Q$, margin factors, Appendix~\ref{app:A.3}), $s$ (a run or star index, \S\ref{sec:6.1} and
Appendix~\ref{app:A}) and $\nu$ (a slot index, \S\ref{sec:6.3}).}\label{tab:notation}
\end{table}

\section{Two vertices: a residue}\label{sec:3}

Throughout this section $N = \ell^k$ is a power of an odd prime $\ell$. Put $\zeta \coloneqq e^{2\pi i/N}$, $z \coloneqq e^{i\pi/N}$, and
let $\mathfrak{p} = (1 - \zeta)$, the prime of $\mathbb{Z}[\zeta]$ above $\ell$; it is totally ramified, so reduction is a ring map
$\varepsilon \colon \mathbb{Z}[\zeta] \to \Fl$ with $\varepsilon(\zeta) = 1$. Since $N$ is odd, $z = -\zeta^{(N+1)/2} \in \mathbb{Z}[\zeta]$ and $\varepsilon(z) = -1$.

Take $\Delta$ with circumdiameter $1$, placed with side $V_0V_1$ horizontal. The side opposite $V_v$ has length
$\sin(\pi a_v/N)$, and every side copy in $X$ has direction $\pi t/N$ for an integer $t$. So its holonomy $h$ satisfies
\begin{equation}\label{eq:2iv}
2ih = z^{t}\bigl(z^{a} - z^{-a}\bigr) = z^{t - a}(\zeta^{a} - 1) \in \mathfrak{p}, \qquad a = a_v .
\end{equation}
Let $\Lambda \subset \mathbb{C}$ be the group generated by the holonomies of the side copies; it contains the holonomy of every
relative cycle in $H_1(X, \Sigma; \mathbb{Z})$, since the side copies are the edges of a cell structure with vertex set $\Sigma$. By
\eqref{eq:2iv}, $2i\Lambda \subset \mathfrak{p}$, so
\[ \varrho \colon \Lambda \to \Fl, \qquad \varrho(w) \coloneqq \varepsilon\Bigl(\frac{2iw}{\zeta - 1}\Bigr) \]
is a well-defined homomorphism, and on a side copy opposite $V_v$, by \eqref{eq:2iv},
$\varrho(h) = \varepsilon(z^{t-a})\,\varepsilon(1 + \zeta + \cdots + \zeta^{a - 1}) = \pm a_v$.

\begin{lemma}\label{lem:rinv}
$\varrho(gw) = \varrho(w)$ for every $g \in D_N$ and $w \in \Lambda$.
\end{lemma}

\begin{proof}
A rotation multiplies $w$ by a power of $\zeta$, and $\varepsilon(\zeta) = 1$. A reflection is $w \mapsto \zeta^{j}\bar w$ for some $j$. Write
$2iw = (\zeta - 1)q$ with $q \in \mathbb{Z}[\zeta]$; then $2i\zeta^j\bar w = -\zeta^j\,\overline{2iw} = -\zeta^{j}(\zeta^{-1} - 1)\bar q = \zeta^{j-1}(\zeta - 1)\bar q$, so
$\varrho(\zeta^j\bar w) = \varepsilon(\zeta^{j-1}\bar q) = \varepsilon(\bar q) = \varepsilon(q)$: complex conjugation preserves $\mathfrak{p}$ and acts trivially on
$\mathbb{Z}[\zeta]/\mathfrak{p} = \Fl$.
\end{proof}

The side copies of one side of $\Delta$ are its images under $D_N$, so by Lemma~\ref{lem:rinv} $\varrho$ takes the same value on all
copies of the oriented side $V_x \to V_y$. Since the three oriented sides of $\Delta$ sum to zero there is a function $\phi$ on
the vertex types with $\varrho(V_x \to V_y) = \phi(y) - \phi(x)$ ($\phi(0) = 0$), and each difference $\phi(w) - \phi(u)$, $u \neq w$, is
$\varrho$ of the side $V_u \to V_w$, which is $\pm a_v$, $v$ the third type. Extending $\phi$ to $0$-chains on $\Sigma$ by type, we
get $\varrho \circ \hol = \phi \circ \partial$ on $1$-chains of side copies, hence on $H_1(X, \Sigma; \mathbb{Z})$.

\begin{proposition}\label{prop:2vx}
Let $N = \ell^k$ be an odd prime power and $c \in H_1(X, \Sigma; \mathbb{Z})$ with $\partial c = P_w - P_u$, where $P_u$, $P_w$ are marked
points of types $u \neq w$. If $\hol c$ is perpendicular to a side copy, then $\ell \mid a_v$, $v$ the third type. In particular,
a prong of the perpendicular class from $V_u$ to $V_w$, $u \neq w$, exists only if $\ell \mid a_v$; at prime $N$ there is none.
\end{proposition}

\begin{proof}
Let $\tau \in D_N$ be the reflection in the direction of the side copy. Then $\tau(\hol c) = -\hol c$, so by Lemma~\ref{lem:rinv}
$\varrho(\hol c) = \varrho(-\hol c) = -\varrho(\hol c)$, and $\varrho(\hol c) = 0$ since $\ell$ is odd. But $\varrho(\hol c) = \phi(w) - \phi(u) = \pm a_v$. So $\ell \mid a_v$.
A prong from $V_u$ to $V_w$ lifts to a saddle connection, whose class has boundary $P_w - P_u$ and holonomy in a direction of
$C$, which is perpendicular to a side copy. At prime $N$, $0 < a_v < N$.
\end{proof}

The proof uses neither straightness nor the number of points of each type, so it applies to any relative class, realised
by a saddle connection or not. At $N$ with two distinct prime factors it has no analogue (Remark~\ref{rem:noext}). On the
regular octahedron, Fuchs reads the vertex at which a geodesic ends off $p - q \bmod 3$, where $pu + qv$ is its holonomy in a
basis of unit vectors at angle $\pi/3$ \cite[\S 3]{Fuc16}; this is the residue of $pu + qv$ modulo $(1 - \zeta_3)$. On the
regular tetrahedron, Davis, Dods, Traub and Yang read it off $(a, b) \bmod 2$ for the holonomy $au + bv$, the residue modulo the
inert prime $2$, and exclude a geodesic from a vertex to itself because its holonomy would be divisible by $2$, hence not
primitive \cite[Lemma 3.1, Corollary 3.8]{DDTY17}.

\section{Loops, and prime denominators}\label{sec:4}

In this section $N$ is an odd prime. Then $\gcd(a_i, N) = 1$ for each $i$, so each type is a single marked point $P_i$, of
cone angle $2\pi a_i$, fixed by $\rho$ and by $\iota$.

\begin{lemma}\label{lem:hom}
At odd prime $N$, $\hol \colon H_1(X; \mathbb{Q}) \to \mathbb{C}$ is injective.
\end{lemma}

\begin{proof}
This is the eigenspace count for cyclic covers of the sphere branched over three points \cite{AI88}, \cite[Corollary 6.2]{MW18};
we include the short argument. $X/\langle\rho\rangle$ is the double of $\Delta$, a sphere, and $X \to X/\langle\rho\rangle$ has degree $N$ and is totally ramified over the
three vertices. By Riemann--Hurwitz $\chi(X) = 2N - 3(N - 1) = 3 - N$, so $\dim_{\mathbb{Q}} H_1(X; \mathbb{Q}) = N - 1$. The transfer
shows that $1 + \rho_* + \cdots + \rho_*^{N-1}$ acts on $H_1(X; \mathbb{Q})$ through $H_1$ of the sphere, which is $0$; so $\rho_*$
satisfies $\Phi_N$, and $H_1(X; \mathbb{Q})$ is a $\mathbb{Q}(\zeta)$-vector space, $\zeta$ acting as $\rho_*$, of dimension $(N - 1)/(N - 1) = 1$.
Since $\rho$ is a rotation by $2\pi/N$, $\hol(\rho_* c) = \zeta \hol(c)$, so $\hol$ is $\mathbb{Q}(\zeta)$-linear and its kernel is a
$\mathbb{Q}(\zeta)$-subspace of a line. It is not everything ($X$ has positive genus, and its absolute periods span $\mathbb{C}$
over $\mathbb{R}$), so it is $0$.
\end{proof}

\begin{proposition}\label{prop:loop}
Let $N$ be an odd prime and $\gamma$ a saddle connection of $F_\omega$ from $P_u$ to $P_u$. Then $\iota(\gamma) = \gamma^{-1}$; in particular
$\gamma$ is $\iota$-invariant as a set, so blocked.
\end{proposition}

\begin{proof}
Put $\gamma' \coloneqq \iota(\gamma)^{-1}$: since $\iota$ fixes $P_u$ and has linear part $\bar r$, $\gamma'$ is again a saddle connection from $P_u$ to
$P_u$ in direction $\omega$, with $\hol \gamma' = \hol \gamma$. Both are closed curves, and $\hol([\gamma] - [\gamma']) = 0$, so by
Lemma~\ref{lem:hom} $[\gamma] = [\gamma']$ in $H_1(X; \mathbb{Q})$; this class is non-zero, as $\hol \gamma \neq 0$. Suppose $\gamma' \neq \gamma$.

\emph{(i) The configuration.} Distinct leaves of $F_\omega$ have disjoint interiors, so $\gamma \cap \gamma' = \{P_u\}$. At $P_u$ there are
four germs: $\gamma_{\mathrm{out}}$, $\gamma_{\mathrm{in}}$ (the start and the end of $\gamma$, as rays from $P_u$) and $\gamma'_{\mathrm{out}}$,
$\gamma'_{\mathrm{in}}$. They are distinct: out-germs point along $\omega$ and in-germs along $-\omega$, and a saddle connection is
determined by either of its end germs.

\emph{(ii) Two components.} This step is the known fact that distinct homologous saddle connections separate the
surface \cite{EMZ03}; we need the shape of the splitting, so we prove it. If $X \setminus (\gamma \cup \gamma')$ were connected, a closed curve $\delta$ crossing $\gamma$ once and missing
$\gamma'$ would have $\delta\cdot\gamma = \pm 1 \neq 0 = \delta\cdot\gamma'$, against $[\gamma] = [\gamma']$. Write $L\gamma$, $R\gamma$ for the two sides of
$\gamma$ (left and right of its direction) and $L\gamma'$, $R\gamma'$ likewise; each lies in one component of the complement. If
$Y$ is a component, the boundary of the $2$-chain $\bar Y$ (oriented with $Y$ on its left) is $(n_L - n_R)\gamma + (n'_L - n'_R)\gamma'$,
where $n_L, n_R \in \{0, 1\}$ record which sides of $\gamma$ lie in $Y$ and $n'_L, n'_R$ those of $\gamma'$. It is null-homologous, and
$[\gamma] = [\gamma'] \neq 0$, so $(n_L - n_R) + (n'_L - n'_R) = 0$: every component contains as many right sides as left sides. Each component contains a
side ($X$ is connected), hence at least two of the four sides; there are at least two components; so there are exactly
two, each containing one left and one right side: either
$\{L\gamma, R\gamma\} \sqcup \{L\gamma', R\gamma'\}$ or $\{L\gamma, R\gamma'\} \sqcup \{R\gamma, L\gamma'\}$. The four germs cut a small disc about $P_u$
into four sectors, each in the complement, and since two germs belong to each curve some sector lies between a germ of
$\gamma$ and a germ of $\gamma'$; it meets a side of each. That excludes the first splitting. So the components are
$A \supset \{L\gamma, R\gamma'\}$ and $B \supset \{R\gamma, L\gamma'\}$.

\emph{(iii) The cyclic order.} Orient the link of $P_u$ counterclockwise. The sector just counterclockwise of an out-germ
lies to the left of its curve, and the sector just counterclockwise of an in-germ to its right; so the sector
counterclockwise of $\gamma_{\mathrm{out}}$, $\gamma_{\mathrm{in}}$, $\gamma'_{\mathrm{out}}$, $\gamma'_{\mathrm{in}}$ lies in $A$, $B$, $B$, $A$
respectively, and the sector clockwise of each in the other component. A sector between consecutive germs lies in one
component, so the germ following a given germ, counterclockwise, must have on its clockwise side the component that the
given germ has on its counterclockwise side. This leaves exactly two cyclic orders of the four germs:
\[ \mathcal{O}_1 = (\gamma_{\mathrm{out}}, \gamma_{\mathrm{in}}, \gamma'_{\mathrm{in}}, \gamma'_{\mathrm{out}}), \qquad
   \mathcal{O}_2 = (\gamma_{\mathrm{out}}, \gamma'_{\mathrm{out}}, \gamma'_{\mathrm{in}}, \gamma_{\mathrm{in}}) \]
(Figure~\ref{fig:loop}); for instance, after $\gamma_{\mathrm{out}}$ must come $\gamma_{\mathrm{in}}$ or $\gamma'_{\mathrm{out}}$. Now $\iota$ fixes $P_u$ and maps the
set of four germs to itself: $\gamma_{\mathrm{out}} \mapsto \gamma'_{\mathrm{in}}$ and $\gamma_{\mathrm{in}} \mapsto \gamma'_{\mathrm{out}}$, since
$\iota(\gamma) = \gamma'^{-1}$, and vice versa. Being orientation-reversing, it carries the counterclockwise order of the germs to
the clockwise order of their images. If the germs occur in the order $\mathcal{O}_1$, their images, read clockwise, are
$(\gamma'_{\mathrm{in}}, \gamma'_{\mathrm{out}}, \gamma_{\mathrm{out}}, \gamma_{\mathrm{in}})$, so read counterclockwise they are
$(\gamma_{\mathrm{in}}, \gamma_{\mathrm{out}}, \gamma'_{\mathrm{out}}, \gamma'_{\mathrm{in}})$, which is $\mathcal{O}_2$; likewise $\mathcal{O}_2$ goes to $\mathcal{O}_1$. But $\iota$
maps the configuration of the four germs at $P_u$ onto itself, so the cyclic order actually realised must be carried to
itself. It is neither $\mathcal{O}_1$ nor $\mathcal{O}_2$: a contradiction. Hence $\gamma' = \gamma$, that is $\iota(\gamma) = \gamma^{-1}$.
\end{proof}

On Platonic surfaces, Athreya, Aulicino and Hooper \cite[Proposition 5.1]{AAH22} and Troubetzkoy \cite{Tro23} exclude closed
saddle connections with a half-turn about the midpoint, which reverses the saddle connection and so would fix its endpoint.
There the involution preserves orientation and maps the saddle connection to itself by the symmetry of the surface; here
Lemma~\ref{lem:hom} supplies only a homologous partner, and the orientation-reversing $\iota$ is what forces it to coincide.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig2.pdf}
\caption{Step (iii) of the proof of Proposition~\ref{prop:loop}, schematically. The link of $P_u$ (of length $2\pi a_u$) is
drawn as a circle, angles not to scale: in fact out-germs point along $\omega$ and in-germs along $-\omega$, on different
sheets of the cone point. The sector just counterclockwise (grey arrow) of an out-germ lies to the left of its curve,
that of an in-germ to its right; with step (ii) this puts each sector in $A$ or $B$ as shown. Only the cyclic orders
$\mathcal{O}_1$ and $\mathcal{O}_2$ are consistent, and the orientation-reversing $\iota$, which sends
$\gamma_{\mathrm{out}} \mapsto \gamma'_{\mathrm{in}}$ and $\gamma_{\mathrm{in}} \mapsto \gamma'_{\mathrm{out}}$, exchanges them.}\label{fig:loop}
\end{figure}

\begin{theorem}\label{thm:A}
Let $N$ be an odd prime. Then the perpendicular class has $p = 0$. It is completely periodic, has property $(\perp)$ ---
every regular billiard path with direction in $C$ meets a side at a right angle --- and every saddle connection in a direction
of $C$ crosses a side perpendicular to it. Conjecture~\ref{conj:84} holds at $N$, and so does Boshernitzan's
Conjecture~2.2(b) for $\Delta$ placed with a side horizontal.
\end{theorem}

\begin{proof}
Let $\gamma$ be a prong that reaches a vertex. If it ends at a vertex of another type it does not exist, by
Proposition~\ref{prop:2vx}. Otherwise its lift is a saddle connection from $P_u$ to $P_u$ (each type is one point), which is
$\iota$-invariant by Proposition~\ref{prop:loop}; by (D) the prong meets a side at a right angle. So no prong is swapped: $p = 0$.
By (P) the class is completely periodic, and by Theorem~\ref{thm:B} below with $p = 0$ (whose proof does not use this
theorem) it has property $(\perp)$. By (T) and (D) every saddle connection is then blocked, so it crosses a vertical arc. Conjecture~2.2(b) follows by \cite[Corollary 7.9]{SPO}.
\end{proof}

\section{The length criterion}\label{sec:5}

In this section $N$ is odd. By (T), (D) and Remark~\ref{lem:H}, every saddle connection of $F_\omega$ is blocked or one of the
$2p$ members of the swapped pairs.

\begin{lemma}\label{lem:sides}
Orient each saddle connection along $\omega$. If $e$ is a saddle connection, $e^\ast$ the saddle connection $\iota(e)$ oriented
along $\omega$, then $\iota$ maps the left side of $e$ to the left side of $e^\ast$, and the right to the right.
\end{lemma}

\begin{proof}
In a flat chart with $\omega = \partial_x$ the map $\iota$ is $(x, y) \mapsto (-x + c, y + c')$, its linear part $\bar r$ fixing the
direction perpendicular to $\omega$. It sends $e = \{y = 0\}$ to $\{y = c'\}$ and the left side $\{y > 0\}$ to $\{y > c'\}$, the left side of
$\{y = c'\}$ oriented along $\omega$.
\end{proof}

\begin{lemma}\label{lem:inv}
(a) An open cylinder or minimal component of $F_\omega$ that meets $\Fix(\iota)$ is an invariant cylinder; every closed leaf of an
invariant cylinder is mapped to itself and crosses $\Fix(\iota)$ twice. (b) Both regions beside a blocked saddle connection
are invariant cylinders. (c) No swapped saddle connection meets $\Fix(\iota)$ in its interior. (d) $\Fix(\iota) \cap X^\circ \subseteq \cK$.
(e) Every regular billiard path with direction in $C$ meets a side at a right angle if and only if $\cF = \emptyset$.
\end{lemma}

\begin{proof}
(a) By (R) almost every point of $\Fix(\iota)$ inside the region lies on a closed leaf, so the region is a cylinder; such a
leaf passes through a fixed point of $\iota$ and $\iota$ maps it to a leaf through the same point, so to itself; so $\iota$ maps the
cylinder to itself. On an invariant cylinder, with coordinates $(\theta, y)$, $\theta$ along the leaves and $y \in (0, w)$
across, $\iota$ is $(\theta, y) \mapsto (c - \theta, \phi(y))$ with $\phi$ an isometry of $(0, w)$, increasing by Lemma~\ref{lem:sides}; so $\phi$
is the identity, every leaf is invariant, and $\iota$ reverses each leaf, fixing exactly two of its points. (b) The vertical arc
through the midpoint crosses the connection and enters both regions; apply (a). (c) A point of $\Fix(\iota)$ in the interior of $e$
also lies on $\iota(e)$, and distinct parallel saddle connections share no interior point. (d) A point of $\Fix(\iota) \cap X^\circ$ is
an interior point of a vertical arc. It lies either in an open region, which meets $\Fix(\iota)$ and so is an invariant
cylinder by (a), or on a saddle connection crossing the arc, which is blocked by (c) and so bounds invariant cylinders
by (b). (e) A right-angle collision with a side is a crossing of a side copy perpendicular to $\omega$, that is of a vertical
arc. If $\cF = \emptyset$ every regular leaf lies in an open invariant cylinder and crosses a vertical arc by (a). If $\cF \neq \emptyset$, it
contains a regular leaf (there are finitely many separatrices), which by (d) never meets $\Fix(\iota)$.
\end{proof}

\begin{theorem}\label{thm:B}
Let $N$ be odd and $\lambda_1, \ldots, \lambda_p$ the lengths of the swapped pairs of the perpendicular class ($\lambda_i$ the length of
either prong of the $i$th pair). If $\sum_i \varepsilon_i \lambda_i \neq 0$ for every $\varepsilon \in \{-1, 0, 1\}^p \setminus \{0\}$, then the class
has property $(\perp)$: every regular billiard path with direction in the class meets a side at a right angle, the class is
completely periodic, and every cylinder of $F_\omega$ is invariant. Conjecture~2.2(b) then holds for $\Delta$ placed with a side
horizontal. In particular all of this holds whenever $p \leq 1$.
\end{theorem}

\begin{proof}
$F_\omega$ decomposes $X$ into finitely many cylinders and minimal components, bounded by finitely many saddle connections.
$\cK$ is the union of the closed invariant cylinders (minus $\Sigma$), so $\cF$ is a union of free cylinders, minimal components
and whole saddle connections. Let $W$ be a component of $\cF$. $\cK$ is non-empty (by (R) and Lemma~\ref{lem:inv}(a)) and $X^\circ$ is
connected, so $W$ has non-empty frontier in $X^\circ$. The frontier is a finite union of open saddle connections, each with $W$
on one side and an invariant cylinder on the other; a connection with $\cF$ on both sides lies in $\cF$, hence in $W$. By
Lemma~\ref{lem:inv}(b) each frontier connection is swapped. For a frontier connection $e$ write $e_W$ for its side facing $W$.

\emph{The balance.} Cut $X$ along the union $\Gamma$ of the saddle connections of $F_\omega$; the closure of $W \setminus \Gamma$ in the cut surface is a compact
surface with piecewise geodesic boundary, and its fundamental chain, pushed to $X$, is a $2$-chain whose boundary is
$\sum_{e_W = L e} e - \sum_{e_W = R e} e$ (each $e$ oriented along $\omega$; a connection with $W$ on both sides cancels, and a marked
point where $W$ touches itself contributes nothing to a $1$-chain). With $\lambda(e) \coloneqq |\hol e|$, so that $\hol e = \lambda(e)\,\omega$,
integrating the closed form $dz$ over this boundary
gives
\begin{equation}\label{eq:balance}
\sum_{e_W = Le} \lambda(e) = \sum_{e_W = Re} \lambda(e).
\end{equation}
For the $i$th pair $\{\gamma_i, \iota\gamma_i\}$ let $l_i$ (resp.\ $r_i$) be the number of its frontier connections whose left (resp.\ right)
side faces $W$; the two members have the same length $\lambda_i$, so \eqref{eq:balance} reads $\sum_i (l_i - r_i)\lambda_i = 0$.

\emph{Case $\iota W \neq W$.} Each invariant cylinder is mapped to itself, so $\iota \cK = \cK$, $\iota\cF = \cF$, $\iota$ permutes the components
of $\cF$, and $\iota W \cap W = \emptyset$. By Lemma~\ref{lem:sides}, if the left side of $\gamma_i$ faces $W$ then the left side of
$\gamma_i^\ast$ faces $\iota W$, so not $W$: hence $l_i, r_i \leq 1$, and the hypothesis forces $l_i = r_i$ for all $i$. The frontier is non-empty and consists of
swapped connections, so some $i$ has $l_i + r_i > 0$, hence $l_i = r_i = 1$: $W$ faces the left side of $e$ and the right side of $e'$, with $e, e' \in \{\gamma_i, \gamma_i^\ast\}$. If $e' = e$ then $W$
lies on both sides of $e$, which is then not a frontier connection. If $e' = e^\ast$ then $\iota W$ faces the right side of $e$
(Lemma~\ref{lem:sides}), so $e$ has $W$ on its left and $\iota W \subset \cF$ on its right, and again is not a frontier connection.

\emph{Case $\iota W = W$.} Then $\iota$ permutes the frontier sides of $W$, and by Lemma~\ref{lem:sides} $l_i, r_i \in \{0, 2\}$. The hypothesis,
applied to $\varepsilon_i = (l_i - r_i)/2$, forces $l_i = r_i$, and as before some $i$ has $l_i + r_i > 0$, so $l_i = r_i = 2$: $W$ faces both sides of $\gamma_i$, which is
then not a frontier connection.

Both cases are contradictory, so $\cF = \emptyset$. Then there is no free cylinder and no minimal component (each would be a
non-empty open subset of $\cF$), and every regular leaf lies in an invariant cylinder; apply Lemma~\ref{lem:inv}(a). With a side
horizontal the class $C$ is the direction set of Conjecture~2.2(b) \cite[Corollary 7.9]{SPO}, so complete periodicity gives
it.
\end{proof}

\begin{remark}[where oddness enters]\label{rem:odd}
Twice. First, $X$ is a translation surface on which $\omega$ orients every leaf, so that Lemma~\ref{lem:sides} holds and $dz$ is
global; and each billiard path has exactly two lifts, so swapped pairs are not forced to come in pairs of equal length. At even
$N$ the argument runs on the translation surface $S_\Delta$ (the unfolding, of which the half-translation surface $X$ is the
quotient by the half-turn at even $N$ \cite[\S 7.1]{SPO}), but there every swapped pair lifts to two pairs of the same length, and the hypothesis fails as soon as
$p \geq 1$; on the half-translation surface itself Lemma~\ref{lem:sides} fails at the horizontal arcs, where $\iota$ exchanges the two
sides. Second, by Remark~\ref{lem:H} no side direction lies in $C$, so every saddle connection that is not blocked is a lift
of a swapped prong, and the hypothesis concerns prong lengths only. At even $N$ the statement is
false (Remark~\ref{rem:even}).
\end{remark}

\begin{remark}\label{rem:poly}
Nothing in the proof uses that $\Delta$ is a triangle: given the polygon analogues of (T), (R), (D), the description of
$\Fix(\iota)$ and the odd half of Remark~\ref{lem:H}, it holds verbatim for rational polygons with odd $N$. Those analogues, and
polygons with odd $N$ where the conclusion fails (so the hypothesis cannot be dropped), are the subject of a
forthcoming paper. (Since \eqref{eq:balance} holds in $H_1(X, \Sigma; \mathbb{Z})$, the same proof works under the alternative hypothesis
of no signed relation among the classes of the $2p$ swapped connections; neither hypothesis is known to imply the other.)
\end{remark}

\section{Sharpness}\label{sec:6}

\subsection{Bands of swapped prongs}\label{sec:6.1}

At composite odd $N$ most swapped prongs we know belong to the following families, and every triangle with $p \geq 2$ in
our censuses lies on one of their bands (\S\ref{sec:8}); other swapped prongs exist (isolated ones, and families of other
shapes). The prongs of a family are \emph{loops} at $V_2$: from $V_2$ the path winds around $q$ successive images of $V_0$ ---
fans of copies of $\Delta$, which we call \emph{stars} --- and returns to an image of $V_2$ (Figure~\ref{fig:band}). They are thus
of the kind that Proposition~\ref{prop:loop} excludes at prime $N$; at composite $N$ the homology argument fails
(Remark~\ref{rem:loops}).

Let $q \geq 3$ be odd and $m \geq 1$, and put
\[ n = q(2m + 1), \quad A = \pi/n, \quad \beta = \pi/q, \quad h = \tfrac{q - 1}{2}, \quad K = \tfrac{n - 2m - 3}{2}, \]
and $d = 4m + 2$, so that $dA = 2\beta$. The \emph{strip} $S_{q,m}$ is the set of triangles with angle $A$ at $V_0$ and
$B = (K + t)A$ at $V_1$, $0 < t < 1$. Since $(K + 1)A = \pi/2 - \beta/2$, the angle at $V_2$ is $\Gamma = \pi/2 + \beta/2 - tA$. We measure
directions with $V_0V_1$ along the positive real axis and $V_2$ above it. Label the sides $0 = V_0V_1$, $1 = V_1V_2$, $2 = V_2V_0$ and
write a bounce word as runs of the letters $0, 2$ (reflections in the two sides at $V_0$, so a run turns the path around an
image of $V_0$) separated by single letters $1$ (which move it to the next star). For $j = 0, \ldots, m - 1$ let $W_{q,m,j}$ be the
word with $q$ runs, of lengths
\[ 2j + 1, \quad r_1 + 2j, \ldots, r_h + 2j, \quad f_{h+1} - 2j, \ldots, f_{q-2} - 2j, \quad 4m - 1 - 2j, \]
where $r_s = sd + 2$ and $f_s = (q - s)d - 2$: the first run is $(02)^j0$, the \emph{rising} runs are $(20)^{(r_s + 2j)/2}$
($1 \leq s \leq h$), the \emph{falling} runs are $(02)^{(f_s - 2j)/2}$ ($h < s \leq q - 2$), and the last run is $(02)^{2m-1-j}0$. Each
inner run turns the path through an angle $\equiv 2s\beta + 2A \pmod{2\pi}$, so the condition that the word closes becomes a sum
over the $q$-th roots of unity, which vanishes (Appendix~\ref{app:A.2}).

\begin{proposition}\label{prop:band}
Let $t_{\mathrm{up}} \in (0, 1)$ be the unique root of
\begin{equation}\label{eq:star}
\sin(\tfrac{3\beta}{2} - A)\sin((1 - t)A)\cos(\tfrac{\beta}{2} - tA) = \sin(tA)\cos(\tfrac{\beta}{2} + A - tA)\sin(\tfrac{\beta}{2} - A).
\end{equation}
Then $t_{\mathrm{up}} > 2/3$, and for every $t \in (0, t_{\mathrm{up}})$ and every $j = 0, \ldots, m - 1$ the billiard path leaving $V_2$ in
direction $\psi_j = -\pi/2 + (t - j)A$ has bounce word $W_{q,m,j}$ and ends at $V_2$, with no vertex between and no side met at a
right angle. If $N$ is odd, $\psi_j$ lies in the perpendicular class, and these are $m$ distinct swapped pairs: $p \geq m$.
\end{proposition}

We call the part $0 < t < t_{\mathrm{up}}$ of the strip the \emph{band} $\mathcal{B}_{q,m}$. The proof of Proposition~\ref{prop:band} develops the
word and writes every \emph{crossing condition} --- that the developed line crosses each side copy on its way in the
interior --- in closed form; it is in Appendix~\ref{app:A}.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig3.pdf}
\caption{The band prong $W_{3,2,0}$ of $(3, 14, 28)$, $N = 45$ ($q = 3$, $m = 2$, $t = 2/3$), developed along its word
$0 \mid (20)^6 \mid (02)^3 0$ from $V_2$ to the image $E$ of $V_2$, and drawn with the prong horizontal; the base copy is shaded.
The copies form three stars, fans of $2$, $13$ and $8$ copies about the images $O_0, O_1, O_2$ of $V_0$. The prong is
realised because every side copy it crosses has its two ends on opposite sides of the prong.}\label{fig:band}
\end{figure}

At $q = 3$, $t = 2/3$ and $t = 1/3$ the triangles are $(3, 6m + 2, 12m + 4)$ and $(3, 6m + 1, 12m + 5)$, and the words $W_{3,m,j}$
reversed are those of \cite[Proposition 8.2]{SPO}; the proposition extends that construction to every odd $q$ and to
the whole band. Every odd composite $n$ and every factorisation $n = q(2m + 1)$, $q, 2m + 1 \geq 3$, gives a band at $A = \pi/n$,
and distinct factorisations give disjoint strips (distinct $K$). On a band, $\gcd(a_0, N) = N/n \geq 3$, consistent with
Conjecture~\ref{conj:84}.

\subsection{The length law}\label{sec:6.2}

\begin{proposition}\label{prop:cos}
In the setting of Proposition~\ref{prop:band}, with circumdiameter $1$, the prong $W_{q,m,j}$ has length
\[ \lambda_j = R\cos\bigl((2m - 1 - 2j)A/2\bigr), \qquad R = \frac{2\sin B\,\cos(tA)}{\sin(\beta/2)} . \]
Hence the $m$ band prongs have distinct lengths, and these are linearly independent over $\mathbb{Q}$ if and only if $m \leq \varphi(n)/2$.
\end{proposition}

\begin{proof}
The endpoint $E_j$ of the developed prong is computed in Appendix~\ref{app:A} (\S\ref{app:A.3}), where it is shown that
$(E_j - V_2)e^{-i\psi_j} = \lambda_j$, real and positive. The values $\cos(kA/2)$, $k = 1, 3, \ldots, 2m - 1$, are distinct and positive. For
odd $k$, $\cos(k\theta)/\cos\theta$ is a polynomial of degree $(k - 1)/2$ in $\cos 2\theta$, so $\lambda_j/(R\cos(A/2))$ is a rational polynomial of
degree $m - 1 - j$ in $c = \cos(\pi/n)$. These $m$ polynomials have degrees $0, \ldots, m - 1$, so the lengths are $\mathbb{Q}$-independent
if and only if $1, c, \ldots, c^{m-1}$ are, that is, if and only if $m \leq [\mathbb{Q}(c) : \mathbb{Q}] = \varphi(n)/2$ ($n$ odd).
\end{proof}

\begin{corollary}\label{cor:bandB}
Let $\Delta$ lie on the band $\mathcal{B}_{q,m}$, with $N$ odd and $m \leq \varphi(n)/2$. If every swapped pair of $\Delta$ is one of the
$m$ band prongs, then $p = m$ and the perpendicular class has property $(\perp)$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:cos} and Theorem~\ref{thm:B}.
\end{proof}

The condition $m \leq \varphi(n)/2$ is mild. It reads $\varphi(n) \geq (n - q)/q$, and $\varphi(n)/n = \prod_{\ell \mid n}(1 - 1/\ell) > 1/3$ unless $n$ has at
least eight distinct (odd) prime factors; so it holds for every $n < 3\cdot5\cdot7\cdot11\cdot13\cdot17\cdot19\cdot23 = 111\,546\,435$. For $q = 3$ it first
fails at that $n$, that is at $m = 18\,591\,072$.

The hypothesis of Corollary~\ref{cor:bandB} is not automatic. A second band can cross the realised part of a first, and then
the triangle has swapped pairs outside the run; at some such points two swapped pairs have \emph{equal} length, and they
bound free cylinders (\S\ref{sec:6.4}). What we can prove is that on the two lines of the note's families the band prongs
are all.

\subsection{The note's families}\label{sec:6.3}

\begin{theorem}\label{thm:C}
For every $m \geq 1$, in the perpendicular class of $\Delta_1 = (3, 6m + 2, 12m + 4)$ and of $\Delta_2 = (3, 6m + 1, 12m + 5)$ ($N = 18m + 9$)
every prong meets a side at a right angle except the $m$ band prongs $W_{3,m,j}$ ($t = 2/3$, resp.\ $1/3$) and their reverses.
So $p = m$, the swapped-pair lengths are those of Proposition~\ref{prop:cos}, and if $m \leq \varphi(6m + 3)/2$ --- in particular for
$m < 18\,591\,072$ --- the class has property $(\perp)$.
\end{theorem}

The proof is computer-assisted; Appendix~\ref{app:B} gives it in full. In outline: the $N - 2m = 16m + 9$ slots other than those
of the band prongs and their reverses fall, for $m \geq 7$, into finitely many \emph{word families} ($28$, resp.\ $24$), within each of which
the bounce word is affine in $m$ and in the position $\nu$ of the slot along its vertex. Each family's crossing conditions
(\S\ref{sec:6.1}) are signs of finite sums of cosines in $x = \pi/2N$ and $y = \nu x$, with coefficients and frequencies
independent of $m$: $m$ enters only through $x$. So all $m \geq 100$ at once are the region $0 < x \leq \pi/3618$ of the
$(x, y)$-plane, and finitely many interval computations (Taylor models of the conditions, which degenerate at $x = 0$,
divided by the right power of $x$) certify them there; for $m < 100$ they are checked slot by slot, with rigorous error
bounds. Each family ends with a
right-angle collision, an exact identity. Four boundaries between consecutive families per triangle are transcendental,
and there one needs that no slot lies \emph{on} the boundary: a Mann-type argument on vanishing sums of roots of unity
shows the boundary function never vanishes at an integer point (Proposition~\ref{prop:graze}). Once the prongs of these $16m + 9$
slots are known to meet a side at a right angle, $p = m$ follows by counting.

Theorem~\ref{thm:C} closes \cite[Remark 8.3]{SPO}. It gives infinite families with $p$ unbounded on which complete periodicity, and
property $(\perp)$, are proved although $p \neq 0$.

\subsection{Free cylinders}\label{sec:6.4}

\begin{theorem}\label{thm:D}
For each row $(n, |c|, J)$ of the table below, every primitive triangle with angles $(\pi/n, B, \pi - \pi/n - B)$, $N$ odd and $Bn/\pi \in J$,
has two free cylinders in its perpendicular class, exchanged by $\iota$, whose cores have $|c|$ bounces and direction $\psi$ given in
the table. So property $(\perp)$ fails
on infinitely many triangles.
\begin{center}
\begin{tabular}{cccc}
\toprule
$n$ & $|c|$ & direction $\psi - \pi/2$ & $J$ \\
\midrule
$9$ & $576$ & $11B - 16A$ & $[2.02159990,\ 2.02191910]$ \\
$15$ & $712$ & $-5B - 14A$ & $[4.01917575,\ 4.01943080]$ \\
$15$ & $756$ & $-11B + 8A$ & $[4.02988894,\ 4.03003593]$ \\
$27$ & $1408$ & $-3B + 18A$ & $[8.02604251,\ 8.02619503]$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}[Proof (outline; Appendix~\ref{app:C})]
For each row an explicit cyclic word $c$ closes, identically in $B$ on the line $A = \pi/n$, by a translation in the stated
direction, which lies in the perpendicular class at every rational point; a ball-arithmetic certificate shows that the
strip of parallel paths with itinerary $c$ has positive width for $Bn/\pi \in J$. So $c$ is the core of a cylinder. The
involution $\iota$ reverses the leaves and keeps the side labels, so $\iota$ of this cylinder has itinerary $c$ reversed, and $c$ is not a
cyclic rotation of its reverse; a maximal cylinder contains no marked point, so its leaves share one cyclic itinerary,
and the two cylinders are distinct.
\end{proof}

By Theorem~\ref{thm:B} these triangles have swapped pairs with a signed relation among their lengths. At the two points where we
examined the boundary, $(137, 277, 819)$ ($n = 9$) and $(103, 414, 1028)$ ($n = 15$), the relation is the simplest possible: each free
cylinder is bounded by one connection from each of two swapped pairs of exactly equal holonomy. We have not found a minimal
component at odd $N$ (\S\ref{sec:8}).

\section{Where the arguments stop}\label{sec:7}

\begin{remark}[two primes]\label{rem:noext}
Let $N$ be odd with at least two prime factors, $u \neq w$ types with $\gcd(a_u, N) = \gcd(a_w, N) = 1$ (so $P_u$, $P_w$ are single points,
fixed by $\rho$), and $e$ a side copy from $P_u$ to $P_w$. For $x \coloneqq \Phi_N(\rho)\,e = \sum_j c_j \rho^j e$, $c_j$ the coefficients of the
cyclotomic polynomial, $\hol x = \Phi_N(\zeta)\hol e = 0$ and $\partial x = \Phi_N(1)(P_w - P_u) = P_w - P_u$, because $\Phi_N(1) = 1$. So every
vector of the absolute period lattice --- perpendicular-class vectors included --- is the holonomy of a relative class with
boundary $P_w - P_u$, whatever $a_v$: no function of holonomy and boundary, equivariant or not, obstructs a two-vertex prong
there. (At $N = \ell^k$ the same chain has $\partial x = \ell(P_w - P_u)$, and $\Phi_N(1) = \ell$ is exactly the index Proposition~\ref{prop:2vx}
detects.) Any proof of the two-vertex half of Conjecture~\ref{conj:84} at such $N$ must use that the prong is straight.
\end{remark}

\begin{remark}[composite $N$, loops]\label{rem:loops}
At composite $N$ with every $\gcd(a_i, N) = 1$ the proof of Proposition~\ref{prop:loop} goes through except at one step: each type
is still one point fixed by $\iota$, and steps (i)--(iii) are topological once $[\gamma] = [\gamma']$ is known, but $H_1(X; \mathbb{Q})$ has an isotypic part for each
$d \mid N$, $d > 1$, holonomy sees only $d = N$, and $\gamma$ need not be homologous to $\gamma'$. Nor is there an algebraic substitute: on the line $A = \pi/n$ of
a band, the word $W_{q,m,0}$ developed formally at the coprime points $(1, k, n - 1 - k)$ closes in a perpendicular-class direction,
and its class has a non-zero component in a lower isotypic part at each of the $25$ scalene such points we checked (and
at $22$ isosceles ones); only the
failure of the word to be realised there prevents a swapped loop. So here too the missing input is realisation.
\end{remark}

\begin{remark}[prime powers]\label{rem:pk}
At $N = \ell^k$, Proposition~\ref{prop:2vx} gives the two-vertex half of Conjecture~\ref{conj:84}. The loop half survives in part; we
sketch the argument. For $d \mid N$,
$1 < d < N$, the $\zeta_d$-part of $H_1(X; \mathbb{Q})$ is the new part of $H_1(X/\langle\rho^d\rangle; \mathbb{Q})$, and $X/\langle\rho^d\rangle$ is a cyclic cover
of degree $d$ of the sphere branched over the vertices $V_i$ with $d \nmid a_i$. If $\ell^{k-1} \mid a_v$ for some $v$, each such cover is
branched over at most two points, hence a sphere, so $H_1(X; \mathbb{Q})$ is its $\zeta_N$-part. By Riemann--Hurwitz
$\chi(X) = 2N - 2(N - 1) - (N - \ell^{k-1})$, so $\dim_{\mathbb{Q}} H_1(X; \mathbb{Q}) = N - \ell^{k-1} = \varphi(N)$: the $\zeta_N$-part has dimension $1$ over
$\mathbb{Q}(\zeta_N)$, and holonomy is injective as in Lemma~\ref{lem:hom}. Then the proof of Proposition~\ref{prop:loop} applies to loops based at the two types $u \neq v$, which are
single points. It does not give $p = 0$: since $\ell \mid a_v$, Proposition~\ref{prop:2vx} does not exclude prongs between the two
single-point types, and prongs from a point of type $v$ (several points, not all fixed by $\iota$) are not covered. When no $a_v$
is divisible by $\ell^{k-1}$, swapped loops can lie in the lower parts (we found them at $N = 81$).
\end{remark}

\begin{remark}[even $N$]\label{rem:even}
At even $N$ the perpendicular classes contain side directions (Remark~\ref{lem:H}), $X$ is a half-translation surface, and
the conclusions of Theorems~\ref{thm:A} and \ref{thm:B} both fail: $(7, 8, 15)$, $N = 30$, has a non-completely-periodic class with $p = 1$
\cite{DR22}, \cite[\S 9]{SPO}. On the translation surface $S_\Delta$ the involution $\iota$ is still orientation-reversing, and the local
step (iii) of Proposition~\ref{prop:loop} applies verbatim.
\end{remark}

\begin{remark}[the side directions]\label{rem:side}
Theorem~\ref{thm:A} concerns the perpendicular class only. The directions parallel to the sides (the multiples of $\pi/N$) need
not be completely periodic even at prime $N$: Boshernitzan's non-closing example, a direction in $(2, 3, 6)$, $N = 11$
\cite[\S 2]{Bos92}, is a side direction \cite[Remark 7.10]{SPO}, and Delecroix and R\"uth found minimal components in side
directions \cite{DR22}. Exactly, as in \S\ref{sec:8}: for $(2, 3, 6)$ the side directions give three cylinders and two
components carrying no periodic orbit (about $30\%$ of the transversal), the perpendicular class seven cylinders; $(1, 3, 9)$,
$N = 13$, behaves in the same way (four cylinders and about $54\%$ without periodic orbits, against eight cylinders). The method
has no counterpart there. The reflection fixing a side direction $\omega'$ also induces an orientation-reversing isometric
involution of $X$ preserving $F_{\omega'}$, but its fixed set consists of side copies parallel to $\omega'$ --- leaves, not
transversals --- so neither (R) nor the dictionary (D) has an analogue.
\end{remark}

\section{Computations}\label{sec:8}

Everything in \S\S\ref{sec:3}--\ref{sec:5} is proved by hand; Proposition~\ref{prop:band} uses exact symbolic identities checked by
computer algebra, and Theorems~\ref{thm:C}, \ref{thm:D} are computer-assisted. The computations below are checks, not inputs.
Prongs were traced exactly, in the cyclotomic field of the triangle, and cylinder decompositions computed exactly from the
interval exchange of the unfolded surface, as in \cite[\S 9]{SPO}.

\begin{itemize}
\tightlist
\item
  \emph{Theorem~\ref{thm:A}.} On every scalene primitive triangle with $N = 19, 23, 29, 31$ ($4\,797$ slots, none capped) every
  prong returns to its own vertex after one right-angle collision; on $5\,119$ stored triangles with prime $N \leq 99$, $p = 0$. No
  two-vertex prong occurs at the primes $17 \leq N \leq 47$ or at $N = 9, 25, 27, 49, 81, 121, 125$ (about $386\,000$ slots, traced to
  $3\,000$ bounces; about $4\%$ reach that cap), while the nine two-vertex prongs known at the composite control values
  $N \leq 75$ are found again (twelve are known in all). Every perpendicular-class loop traced at prime $N$ ($119$, in nine
  triangles with $7 \leq N \leq 17$) is homologous to its $\iota$-partner, as Lemma~\ref{lem:hom} predicts; none of the $80$ closed swapped
  loops known at composite $N \leq 99$ is.
\item
  \emph{Conjecture~\ref{conj:84}.} Among the $10\,588$ scalene triangles with $53 \leq N \leq 99$ odd, $50$ have $p \geq 1$, every one with
  some $\gcd(a_i, N) \geq 3$ (the range $N \leq 51$ is \cite[\S 9]{SPO}). Over the stored censuses ($N \leq 99$ and $N = 105$, $13\,180$
  triangles), $p \geq 1$ occurs on $0$ of the $2\,288$ triangles with composite $N$ and every $\gcd(a_i, N) = 1$, on $52$ of $867$ with some
  $a_i \mid N$ (the band lines of \S\ref{sec:6.1}) and on $42$ of $4\,906$ with some $\gcd(a_i, N) \geq 3$, $a_i \nmid N$.
\item
  \emph{Theorem~\ref{thm:B}.} Every primitive triangle with odd $N \leq 61$ ($3\,162$) has property $(\perp)$, as do the $50$ triangles with
  $p \geq 1$ above. The hypothesis of Theorem~\ref{thm:B} holds, by an exact test in $\mathbb{Z}[\zeta_{4N}]$, on all $68$ triangles with
  $p \geq 1$ in the censuses $N \leq 61$ and $53 \leq N \leq 99$ ($p \leq 5$) and on $74$ points of the families of \S\ref{sec:6.1} with $N \leq 297$ ($p \leq 16$).
  As a check that the test can fail: at even $N \leq 24$, $55$ of $87$ completely periodic perpendicular directions have
  free cylinders.
\item
  \emph{Bands.} On every triangle with $p \geq 2$ in the complete censuses (odd $N \leq 99$, $N = 105$, $N = 315$), and at $12$ family points with $N = 1155$ ($102$ triangles in all), the triangle lies in exactly one strip $S_{q,m}$, $p \leq m$, and the $p$ swapped-pair
  lengths are the $p$ largest values of Proposition~\ref{prop:cos}.
\item
  \emph{Theorem~\ref{thm:C}} is consistent with a direct trace for $4 \leq m \leq 30$ ($p = m$, no prong capped), and with
  \cite[\S 9]{SPO} ($N \leq 303$).
\item
  \emph{Theorem~\ref{thm:D}.} Thirteen exact decompositions at odd $N \leq 5\,475$ find free cylinders, all inside their family's
  certified interval; at all thirteen the class is completely periodic. At two of them the measured cylinder widths agree
  with the certificate's strip width to twelve digits.
\end{itemize}

\emph{Code availability.} The certificates of Theorems~\ref{thm:C} and \ref{thm:D}, the symbolic identities of
Proposition~\ref{prop:band}, the check of Proposition~\ref{prop:cos} and, of the computations above, the band census, the
direct trace for Theorem~\ref{thm:C} and the exact points of Theorem~\ref{thm:D} are deposited at
\url{https://github.com/josh-boorstein/billiards}, directory \texttt{triangles/}, whose manifest maps each one to the
statement it supports. The version used here is release v1.2, archived at Zenodo as
\href{https://doi.org/10.5281/zenodo.24251628}{doi:10.5281/zenodo.24251628}.

\section{Open problems}\label{sec:9}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Conjecture~\ref{conj:84} at composite $N$}, the class with every $\gcd(a_i, N) = 1$ first. It would give complete periodicity
  and property $(\perp)$ on about $60\%$ of triangles with odd $N$ (with Theorem~\ref{thm:A}). Both halves stop at realisation
  (Remarks~\ref{rem:noext}, \ref{rem:loops}).
\item
  \textbf{Prime powers.} Is $p = 0$ at every $N = \ell^k$ with all $\gcd(a_i, N) = 1$? Remark~\ref{rem:pk} gives the loops at two types when
  $\ell^{k-1} \mid a_v$.
\item
  \textbf{Which band points have $p = m$?} On the two lines of Theorem~\ref{thm:C} the band prongs are all. A crossing band adds
  pairs, so a general statement must describe the crossings.
\item
  \textbf{Conjecture~2.2(b) at odd $N$.} By Theorem~\ref{thm:B} a counterexample needs a minimal component bounded by swapped pairs with
  a signed relation among their lengths. Free cylinders of this kind exist (Theorem~\ref{thm:D}); is there a minimal one?
\end{enumerate}

\appendix

\section{The development of the bands}\label{app:A}

We prove Propositions~\ref{prop:band} and \ref{prop:cos}. Notation of \S\ref{sec:6.1}; circumdiameter $1$; frame $V_0 = 0$,
$V_1 = \sin\Gamma$, $V_2 = \sin B\,e^{iA}$; $a = e^{iA}$, $b = e^{iB}$, $\zeta_q = e^{2\pi i/q} = a^d$. Write $\gamma_0 = (3n - 2m - 3)/2$; then
$\pi/2 + B - \gamma_0 A = -\pi/2 + tA = \psi_0$, so $\psi_j - \pi/2 = B - (\gamma_0 + j)A \in (\pi/N)\mathbb{Z}$, and at odd $N$ the direction $\psi_j$ lies in the
perpendicular class (the side directions being multiples of $\pi/N$). We give the case $j = 0$ in full and then the changes for
general $j$. Every identity below marked \emph{(exact)} is an identity of Laurent polynomials in $e^{i\beta/2}$, $e^{iA/2}$,
$e^{itA/2}$, $e^{ik\beta/2}$ (and $e^{ijA/2}$), with the integers $k$, $j$ free, verified by computer algebra; the code is deposited
(\S\ref{sec:8}).

\subsection{Development}\label{app:A.1}
A rising run of length $r$ acts, in the frame of the current image of $V_0$, as the rotation $z \mapsto a^{r}z$, a falling run of length
$f$ as $z \mapsto a^{-f}z$, and the letter $1$ is the reflection $\sigma_1(z) = V_1 + b^{-2}(\bar z - V_1)$ in side $1$. Call the fan of
copies about the $s$-th image of $V_0$ along the word the $s$-th \emph{star} ($s = 0, \ldots, q - 1$) and put $\varepsilon_s = r_s$ for
$1 \leq s \leq h$ and $\varepsilon_s = -f_s$ for $h < s \leq q - 2$. Then $\varepsilon_s A \equiv 2s\beta + 2A \pmod{2\pi}$ for every $s$. Let $G_s$ be the isometry
carrying the base copy to the first copy of star $s$, so $G_1 = \sigma_0\sigma_1$ and $G_{s+1} = G_s \circ \rho_s \circ \sigma_1$ with
$\rho_s(z) = a^{\varepsilon_s}z$. Writing $G_s = O_s + L_s$ ($O_s$ the image of $V_0$, $L_s$ linear or antilinear), induction gives
\[ G_s(z) = \begin{cases} O_s + b^2a^{\tau_{s-1}}z & (s \text{ odd}),\\ O_s + a^{\tau_{s-1}}\bar z & (s \text{ even}),\end{cases} \qquad
   O_s = -2i\sin B\sin\Gamma\cdot b\sum_{l<s}(-1)^l a^{\tau_l}, \]
with $\tau_{2l}A = -2l\beta$ and $\tau_{2l+1}A = 2(l + 1)\beta + 2A$. Let $F(w) \coloneqq \Im\bigl((w - V_2)e^{-i\psi_0}\bigr)$, the signed distance from the line of
the prong (positive on its left), and $F_s(Re^{i\phi}) \coloneqq F(G_s(Re^{i\phi}))$. Then (exact)
\begin{align*}
F_{2k}(Re^{i\phi}) &= F_{2k}(0) + R\cos(2k\beta + (2 - t)A - \phi),\\
F_{2k+1}(Re^{i\phi}) &= F_{2k+1}(0) - R\cos(\phi - (2k + 1)\beta - (2 - t)A),\\
\cos(\beta/2)\,F_s(0) &= \sin B\,\bigl[\sin(\beta/2 - A)\sin(tA)\\ &\qquad\qquad + (-1)^{s+1}\cos(\beta/2 - tA)\cos(s\beta + A)\bigr]
\end{align*}
for $s \geq 1$,
and $F_0(Re^{i\phi}) = R\cos(\phi - tA) - \sin B\cos((1 - t)A)$. The vertices of star $s$ are the $G_s$-images of the base fan's:
images of $V_1$ at $\sin\Gamma\,e^{2iuA}$ and of $V_2$ at $\sin B\,e^{(2u+1)iA}$, $u \in \mathbb{Z}$. The side copies from the centre $O_s$ to
these vertices are the \emph{rays} of the star (ray $u$ in the frame of the base fan), and their far ends its \emph{tips}.

\subsection{Closure and the star centres}\label{app:A.2}
The word ends at the image $E = G_{q-1}(\sin B\,e^{-i(4m-1)A})$ of $V_2$, and $F(E) = 0$ is an identity
(exact): the coefficients
$c_3, c_1, c_{-1}$ of $b^3$, $b$, $b^{-1}$ in $E - V_2$, polynomials in $a$, satisfy
\[ c_3(a) = a^{-2\gamma_0}c_{-1}(a^{-1}), \qquad c_1(a) = a^{-2\gamma_0}c_1(a^{-1}) \]
modulo $\sum_{l<q}\zeta_q^l = 0$ and $a^n = -1$: two sums over all $q$-th roots of unity. So $E$ lies on the line of the prong for every $t$.

From the formula for $F_s(0)$, the centre $O_s$ of star $s$ lies on the side $\operatorname{sign}F_s(0) = (-1)^{s+1}$ for $s \leq h$ and $(-1)^s$
for $s > h$: for $s < h$, $\cos(s\beta + A) \geq \sin(3\beta/2 - A) > \sin(\beta/2 - A)$ and $\cos(\beta/2 - tA) > \sin tA$; for $s > h$,
$s\beta + A \in [\pi/2 + \beta/2 + A, \pi - \beta + A]$, so $|\cos(s\beta + A)| \geq \min(\sin(\beta/2 + A), \cos(\beta - A)) > \sin(\beta/2 - A)$; at $s = h$,
$\cos(h\beta + A) = \sin(\beta/2 - A)$ and $\sin tA < \cos(\beta/2 - tA)$.

\subsection{The conditions}\label{app:A.3}
The word is realised, with every crossing interior, if and only if every side copy it crosses has its endpoints strictly
on opposite sides of the line. In star $s$ a crossed ray needs its tip on the side opposite $O_s$, and the exit through
side $1$ needs the next tip on $O_s$'s side. Within one vertex type the crossed tips form an arithmetic progression of
angles spanning less than $\pi$, and $R\sin(\cdot)$ is concave where positive, so the two extreme tips of each type suffice; an
image of $V_1$ between two crossed images of $V_2$ is implied, since $\sin\Gamma > \sin B\cos A$. The entry of star $s + 1$ is the exit of
star $s$. What remains is the following list of margins, each a positive multiple of the signed distance $\pm F$ of the vertex
named, with the sign that makes the condition read \emph{margin $> 0$} (exact):
\begin{itemize}
\tightlist
\item[J1$(s)$] the $V_1$-vertex of the junction $s \mid s + 1$ ($s = 0, \ldots, q - 2$): margin $P\,S_s + (-1)^s Q$, with
  $P = \sin((1 - t)A)\cos(\beta/2 - tA)$, $Q = \sin(tA)\cos(\beta/2 + A - tA)\sin(\beta/2 - A)$, $S_s = \sin(s\beta + \beta/2 + A)$;
\item[J2$(s)$] the $V_2$-vertex of that junction: margin a positive multiple of $\sin(tA)\cos(\beta/2 + A - tA)\cos((s + 1)\beta/2)\sin(s\beta/2 + A)$
  ($s$ even), resp.\ $\ldots\sin((s + 1)\beta/2)\cos(s\beta/2 + A)$ ($s$ odd);
\item[R2$(s)$] the far $V_2$-extreme of a rising star ($1 \leq s \leq h$): $\cos(\beta/2 + A - tA)\,[\sin((1 - t)A)\sin(s\beta + \beta/2) +
  \sin A\sin(s\beta - \beta/2 + tA) + (-1)^s\sin tA\sin(\beta/2 - A)]$;
\item[F2$(s)$] the near $V_2$-extreme of a falling star ($h < s \leq q - 2$): $\cos(\beta/2 + A - tA)\,[\sin((1 - t)A)\sin(s\beta - \beta/2 + 2A) +
  \sin A\sin(s\beta + \beta/2 + (2 - t)A) + (-1)^{s+1}\sin tA\sin(\beta/2 - A)]$, and in the last star
  $4\sin((1 - t)A)\cos(\beta/2 + A - tA)\sin(\beta/2 - A)\cos(\beta/2 - A)$;
\item[L1, L2] the far extremes of the last star: $\sin A\sin(3\beta/2 - (2t + 1)A)$ and $2\sin A\cos(\beta/2 + A - tA)\sin(\beta - (2 + t)A)$.
\end{itemize}

\emph{Signs, $0 < t < 1$.} J2: every factor is positive, as $(s + 1)\beta/2 < \pi/2$ and $s\beta/2 + A \leq \pi/2 - \beta + A$. R2: the first two terms
are positive ($s\beta + \beta/2 \leq \pi/2$ and $\beta/2 + tA \leq s\beta - \beta/2 + tA \leq \pi/2 - \beta + tA < \pi/2$ for $1 \leq s \leq h$), and
$\sin A\sin(s\beta - \beta/2 + tA) \geq \sin A\sin(\beta/2 + tA) > \sin tA\sin(\beta/2 - A)$. F2: the first sine has argument in
$[\pi/2 + 2A, \pi - 5\beta/2 + 2A] \subset (0, \pi)$; the second has argument in $[\pi/2 + \beta + (2 - t)A, \pi - 3\beta/2 + (2 - t)A] \subset (\pi/2, \pi)$,
where sine decreases, so it is at least $\sin(3\beta/2 - (2 - t)A) > \sin(\beta/2 - A)$ (both arguments in $(0, \pi/2]$, the first larger by
$\beta - (1 - t)A > 0$), which with $\sin A \geq \sin tA$ beats the third term; the last-star margin is a product of positive factors. L1: $3\beta/2 > 3A \geq (2t + 1)A$. L2:
$\beta \geq 3A > (2 + t)A$. J1 for even $s$: $P, Q, S_s > 0$. J1 for odd $s$ requires $P S_s > Q$; $S_s$ is smallest at $s = q - 2$, where
$S_{q-2} = \sin(3\beta/2 - A)$ (the arguments $s\beta + \beta/2 + A$, $1 \leq s \leq q - 2$, lie in $[3\beta/2 + A, \pi - 3\beta/2 + A]$, where sine is concave, and
$\sin(3\beta/2 + A) - \sin(3\beta/2 - A) = 2\cos(3\beta/2)\sin A \geq 0$), and the condition there is \eqref{eq:star} with $>$. The ratio $Q/P$ increases strictly on $(0, 1)$ from $0$ to
$\infty$ ($P = \tfrac12[\sin(\beta/2 + A - 2tA) + \sin(A - \beta/2)]$ decreases, $Q$ increases), so \eqref{eq:star} has one root $t_{\mathrm{up}}$ and every
J1 holds exactly for $t < t_{\mathrm{up}}$. At $t = 2/3$, with $u = \beta/2$, the left side of \eqref{eq:star} minus the right is (exact)
$\tfrac12\sin(A/3)\,[2\cos(3u - 4A/3)\sin(u - A/3) + \sin(5A/3) + \sin A] > 0$, so $t_{\mathrm{up}} > 2/3$.

\emph{Conclusion for $j = 0$.} For $t \in (0, t_{\mathrm{up}})$ every condition holds, so the word is realised from $V_2$ to $E$ with no vertex
between; $E$ is the image of $V_2$ on the base ray $-(4m - 1)$. The direction $\psi_0 = -\pi/2 + tA$ lies in the open angle of directions
$(A - \pi, -B)$ at $V_2$ ($\psi_0 - (A - \pi) = \pi/2 - (1 - t)A > 0$, and $\psi_0 < -B$ because $(2t - 1)A < \beta/2$), so $(V_2, \psi_0)$ is a slot and
the developed segment is its prong. $W_{q,m,0}$ is not a palindrome (first run $1$, last $4m - 1$), so the prong meets no side at a
right angle (a prong that does retraces, and its word is a palindrome), and its end is a different slot at $V_2$.

\emph{General $j$.} The runs shift every $\varepsilon_s$ by $2j$, and the first run is $z \mapsto a^{-2j}\bar z$; so $G^{(j)}_s$ is $a^{-2j}$ times the map
above with the odd-index $\tau$ raised by $2j$, and $e^{-i\psi_j} = a^je^{-i\psi_0}$. With $x \coloneqq (1 + j)A$,
$\cos(\beta/2)F^{(j)}_s(0) = \sin B\,[\sin(\beta/2 - x)\sin tA + (-1)^{s+1}\cos(\beta/2 - tA)\cos(s\beta + x)]$, the star-$s$ formulas acquire $+jA$ in the
phase, and the closure and every condition are again exact identities. The margins are those above, with these changes:
\begin{itemize}
\tightlist
\item[J1$(s)$] $S_s \to \sin(s\beta + \beta/2 + x)$ and $Q \to \sin tA\cos(\beta/2 + A - tA)\sin(\beta/2 - x)$;
\item[J2$(s)$] $\sin(s\beta/2 + A) \to \sin(s\beta/2 + x)$;
\item[R2$(s)$, F2$(s)$] the arguments shifted by $jA$, and the last-star margin $\to \sin((1 - t)A)\cos(\beta/2 + A - tA)\sin(\beta - (2 + j)A)$;
\item[L1] $\to \sin A\sin(3\beta/2 - (2t + 1 + j)A)$;
\item[L2] $\to \sin A\cos(\beta/2 + A - tA)\sin(\beta - (2 + t + j)A)$;
\item[S1--S3] for $j \geq 1$ only, three conditions in the first star: $\sin A\sin(\beta/2 + (1 + j - 2t)A)$,
  $\sin A\cos(\beta/2 + A - tA)\sin((j - t)A)$ and $\cos(\beta/2 + A - tA)\sin((1 - t)A)\sin jA$.
\end{itemize}
All are positive for $t \in (0, 1)$: the arguments above go through with $A$ replaced by $x \leq mA < \beta/2$ where they used $A < \beta/2$, the side of every
star centre is unchanged, and $(m + 2)A \leq \beta$ handles L1, L2 and the last ray. For F2 the second argument now lies in
$(\pi/2, \pi - 3\beta/2 + (2 - t + j)A]$, so its sine is at least $\sin(3\beta/2 - (2 - t + j)A) > \sin(\beta/2 - x)$, the difference of the arguments
being $\beta - (1 - t)A > 0$; and the first argument, $s\beta - \beta/2 + (2 + j)A$, stays in $(0, \pi)$ since $(2 + j)A < 5\beta/2$. The exception is again J1 at $s = q - 2$:
$P\sin(3\beta/2 - x) > \sin tA\cos(\beta/2 + A - tA)\sin(\beta/2 - x)$; since $\sin(3u - x)/\sin(u - x)$ increases in $x \in [0, u)$, it follows from the
case $j = 0$. The direction: $\psi_j - (A - \pi) = \pi/2 - (1 + j - t)A > 0$ and $\psi_j < \psi_0 < -B$. A reversed word $W_{q,m,j}$ starts with
a run $4m - 1 - 2j \geq 2m + 1 > 2j' + 1$, so the $2m$ words and reverses are distinct, and the $m$ pairs are distinct. This
proves Proposition~\ref{prop:band}.

\emph{The endpoint.} For the length law,
\[ E_j = a^{-2j}\bigl[O^{(j)}_{q-1} + a^{\tau_{q-2} + 2j}\sin B\,e^{i(2\beta - 3A - 2jA)}\bigr], \qquad \tau_{q-2}A = \pi - \beta + 2A. \]
The last term is $-\sin B\,e^{i(\beta - A)}$, free of $j$. Summing two geometric series in $e^{2i\beta}$ (using
$e^{2ih\beta} = -e^{-i\beta}$),
$O^{(j)}_{q-1} = -2i\sin B\sin\Gamma\cdot b\cdot(-ie^{i\beta}e^{ix})\cos(\beta/2 - x)/\sin(\beta/2)$ with $x = (1 + j)A$. Projecting with $e^{-i\psi_j} = ia^{j-t}$ and using
$b\,e^{i\beta}e^{ix}a^{-j} = ie^{i(\beta/2 + tA)}$,
\[ (E_j - V_2)e^{-i\psi_j} = 2\sin B\cos(\beta/2 - x)\Bigl[\frac{\sin\Gamma\,e^{i\beta/2}}{\sin(\beta/2)} - ie^{i(\beta/2 - tA)}\Bigr]. \]
Since $\sin\Gamma = \cos(\beta/2 - tA)$, the imaginary part vanishes and the real part is
$\cos(\beta/2 - tA)\cot(\beta/2) + \sin(\beta/2 - tA) = \cos(tA)/\sin(\beta/2)$. With $\beta/2 - x = (2m - 1 - 2j)A/2$ this is $\lambda_j$, proving
Proposition~\ref{prop:cos}.

\section{The certificate for Theorem~\ref{thm:C}}\label{app:B}

Fix one of the two triangles and $m$. The $N = 18m + 9$ slots lie at the three vertices; at each vertex we split them by
residue modulo $3$ into \emph{strands} (slots three apart differ in direction by $3\pi/N$, the angle $A$ at $V_0$) and index a slot by its position $\nu$ in its strand. Following a slot's prong
produces a bounce word, written as runs in the letters $0, 2$ separated by letters $1$, as in \S\ref{sec:6.1}.

\textbf{Word families.} A \emph{word family} is a set of slots in one strand, $\mathrm{lo}(m) \leq \nu \leq \mathrm{hi}(m)$, together with a word
whose run lengths are affine functions of $(m, \nu)$ and a terminal event (a right-angle collision on a given letter, or arrival
at a given vertex). For a family, a parity class of $(m, \nu)$ and a slot, every vertex image of the developed word is a sum of
roots of unity $\zeta_{4N}^{a m + b \nu + c}$ with fixed rational $a, b, c$, so each crossing condition (an extreme crossed
ray of each type on the side opposite its star centre; the exit ray on the centre's side; the span of each run below $\pi$) is
the sign of a finite cosine sum
\[ f(m, \nu) = \sum_k c_k\cos\bigl((a_k m + b_k \nu + c'_k)\pi/2N\bigr), \]
and the terminal event is the vanishing of another. A slot is \emph{certified} when all its crossing conditions hold strictly
and the terminal sum vanishes; then the developed line realises the word and the prong ends as stated. Since $N = 18m + 9$,
$m\pi/2N = \pi/36 - x/2$ with $x \coloneqq \pi/2N$, and with $y \coloneqq tx$ each $f$ is a trigonometric polynomial in $(x, y)$ with fixed
frequencies. The perpendicular endings are identities: each terminal sum vanishes identically in $(x, y)$, verified exactly
in $\mathbb{Q}(\zeta_L)$ (for a family consisting of a single $\nu$ per $m$, after substituting $\nu = \mathrm{lo}(m)$).

There are $28$ (for $\Delta_1$) and $24$ (for $\Delta_2$) families ending at a right angle, plus the band prongs. Their ranges
$[\mathrm{lo}(m), \mathrm{hi}(m)]$ are bounded by affine functions of $m$ (floors of affine functions), except at four boundaries per triangle,
which are \emph{transcendental}: the boundary between families $i$ and $i + 1$ is the sign change of one cosine sum $f_i$.

\begin{proposition}\label{prop:graze}
Each of the eight transcendental boundary functions has the form $\sum_{k=1}^{4} A_k\cos((6\nu + o_k)\pi/2N)$ with
$A_k \in \{2, 2\sqrt3\}$, at most one $A_k = 2\sqrt3$, and $o_k$ affine in $m$, and does not vanish at any integer point $(m, \nu)$, $m \geq 1$.
\end{proposition}

\begin{proof}
The four-term form is an exact identity. Write $f = \tfrac12\sum_k(Z_k + \bar Z_k)$ with $Z_k = A_k\xi^{6\nu + o_k}$, $\xi = e^{i\pi/2N}$; a term
with $A_k = 2$ is $2$ times one root of unity, a term with $A_k = 2\sqrt3$ is $2$ times two roots of unity of ratio $e^{i\pi/3}$. So $f$ is
$\tfrac12 \cdot 2 = 1$ times a sum of at most ten roots of unity with coefficient $1$. By Mann's theorem \cite{Man65} a minimal vanishing
sub-sum of at most ten roots, after rotation, consists of $M$-th roots of unity with $M$ squarefree and divisible only by
primes at most $7$, so of $210$-th roots of unity. The ratio of two roots from different terms on the same side (both from the $Z_k$, or both
from the $\bar Z_k$) is $\nu$-free, of the form $\xi^{\alpha m + \beta'}$, and outside an explicit finite set $\mathcal{E}$ of values of $m$ none lies in
$\mu_{210}$. So off $\mathcal{E}$ a minimal vanishing sub-sum contains roots from at most one term on each side, and it cannot lie on
one side only. The single $2\sqrt3$-term cannot be split between sub-sums, nor matched with a term with $A_k = 2$: either would
need a same-side ratio $e^{\pm i\pi/3}$ between distinct terms, excluded off $\mathcal{E}$; so it can only be matched with its own conjugate. Hence $f = 0$ forces a perfect matching $Z_i = -\bar Z_j$ between terms of equal weight, each a
congruence $12\nu + o_i + o_j \equiv 2N \pmod{4N}$; the differences of two such congruences are $\nu$-free and leave finitely many $m$, each
checked over $\nu$ modulo $4N$: no matching is solvable. For all eight
functions $\mathcal{E} = \{2, 3, 17\}$, and there interval arithmetic over a full period in $\nu$ gives $|f| \geq 7.6\cdot10^{-4}$.
\end{proof}

\textbf{The case $m \geq 100$.} The slots of each family lie in the region of the $(x, y)$-plane with $0 < x \leq \pi/3618$ between the lines
$y = \mathrm{lo}(m)x$ and $y = \mathrm{hi}(m)x$, an affine bound $\nu = am + b$ becoming the line $y = a\pi/36 + (b - a/2)x$. Every crossing condition of every family
($2\,084$ for $\Delta_1$, $1\,936$ for $\Delta_2$) is certified to have the required strict sign on its whole region. The certificate
encloses $f/x^k$ by Taylor models, the vanishing order $k \in \{0, 1\}$ at $x = 0$ being decided exactly; where the leading
coefficient vanishes at a rational corner it changes chart, to $y = y_c + sx$ and then to $x = \rho u$ with the factor $x^k$ removed,
splitting at a double zero. Conditions that apply only when a run has length at least $2$ are certified on the
corresponding half-plane, which is lattice-tight because a run's parity is fixed on a parity class. A family with a single
slot per $m$ is certified on its line, in the parity class fixed by that of $m$. Every run length is certified $\geq 1$ (or
identically $0$) on its family's range, by its affine formula. At each transcendental
boundary $i \mid i + 1$, with $f_i$ vanishing on a curve through $(0, y_c)$, every condition of families $i$ and $i + 1$ that is
identically $\pm f_i$ is certified outside the band $|y - y_c| \leq 0.002$, and every other condition across it; each such
condition requires the sign of $f_i$ that $f_i$ itself has in family $i$, and the opposite sign in family $i + 1$. So at a lattice
point in the band, where $f_i \neq 0$ by Proposition~\ref{prop:graze}, the sign of $f_i$ selects a family all of whose conditions
hold.

\textbf{Tiling.} For every $m \geq 7$, exactly: in each strand the first family starts at $\nu = 0$, each family's range ends
one below the next one's start, the last ends at the strand's last slot, and every range is non-empty. The band prongs are
exactly $m$ slots, as Proposition~\ref{prop:band} requires.

\textbf{The case $7 \leq m \leq 100$.} Every one of the $81\,310$ slots per triangle outside the band prongs is assigned to its
family by walking its strand (transcendental boundaries by the sign of $f_i$), and each of its conditions ($787\,290$ for
$\Delta_1$, $737\,279$ for $\Delta_2$) evaluated in double precision with the argument reduced exactly modulo $8N$ and an a priori error
bound $\sum_k|c_k|\cdot10^{-13}$; the check would fall back to interval arithmetic below this bound, which never happens. All hold;
run lengths and spans are checked at every slot.

\textbf{The case $m \leq 6$.} Each prong's word is certified at the point, with interval signs and exact endings in
$\mathbb{Q}(\zeta_{4N})$.

\textbf{Counting.} So all $16m + 9$ slots outside the band prongs end at a right angle, and at most $2m$ slots end at a vertex. A
prong ending at a vertex meets no side at a right angle, so it is not its own reverse and its two end slots are distinct.
Proposition~\ref{prop:band} gives $m$ swapped pairs ($t = 2/3, 1/3 < t_{\mathrm{up}}$), distinct by Proposition~\ref{prop:cos}: $2m$ distinct
slots. So they are all, and $p = m$. This proves Theorem~\ref{thm:C}.

\textbf{Controls.} The certificate can fail: each of the $19$ families whose affine upper bound is not a strand end loses a
certificate when extended one slot further, and at $m = 3, 5$ every perpendicular word with one run changed by $\pm1$
($1\,159$ words) fails.

\section{The certificate for Theorem~\ref{thm:D}}\label{app:C}

For each row, $c$ is an explicit cyclic word of length $|c|$ in the letters $0, 1, 2$ (deposited), with no cyclically adjacent
repeat. On the line $A = \pi/n$, writing $y = e^{iB}$:
\begin{enumerate}
\tightlist
\item[(i)] $|c|$ is even and the linear part of the composite reflection along $c$ is the identity, identically in $y$ (exact, on
  direction monomials);
\item[(ii)] its translation part is $U\,\zeta_{2n}^{e}y^{s}$ with $U$ real on the line (exact in $\mathbb{Q}(\zeta_{2n})[y^{\pm1}]$), so $c$ closes by a
  translation in direction $\psi = \pi/2 + sB + eA$, which lies in the perpendicular class at every rational point of the line;
  $|U| > 0$ on $J$;
\item[(iii)] the width $W(B)$ of the strip of lines in direction $\psi$ with itinerary $c$ --- the minimum, over the crossed side
  copies, of the transverse extent, each a trigonometric polynomial in $B$ with exactly computed coefficients --- is
  positive on $J$, by a Lipschitz bound on adaptive cells ($\min W(\text{ends}) - \mathrm{Lip}\cdot h/2 > 0$) evaluated in ball
  arithmetic \cite{Joh17} at $200$ bits with a rigorous Lipschitz constant; $J$ is a float estimate rounded inward;
\item[(iv)] $c$ is not a cyclic rotation of its reverse.
\end{enumerate}
By (i)--(iii) the lines with itinerary $c$ fill an open strip of closed leaves avoiding every marked point, so a cylinder
$Z$ of the perpendicular class. $\iota$ reverses the leaves and preserves side labels, so $\iota Z$ has itinerary $c$ reversed. A maximal
cylinder contains no marked point (every vertex image is marked), so its leaves share one cyclic itinerary, and by (iv)
$Z \neq \iota Z$: the two maximal cylinders are free. The certificate can fail: $W < 0$ just outside each $J$ (by $2\cdot10^{-5}$ to
$1.6\cdot10^{-4}$), and the true zeros of $W$ lie within $6\cdot10^{-7}$ of $J$.

\section*{Use of AI}
This paper --- its text, its proofs and the code it deposits (Section~\ref{sec:8}, \emph{Code availability}) --- was drafted by an AI
system (Claude, Anthropic) working under the author's direction, and checked by independent AI review
passes and by the exact computations described in Section~\ref{sec:8}. The author has read parts of it
in detail and takes responsibility for its content.


\begin{thebibliography}{EMZ03}

\bibitem[AAH22]{AAH22} J. S. Athreya, D. Aulicino, W. P. Hooper, \emph{Platonic solids and high genus covers of lattice surfaces}, Exp. Math. \textbf{31} (2022), 847--877.

\bibitem[AI88]{AI88} E. Aurell, C. Itzykson, \emph{Rational billiards and algebraic curves}, J. Geom. Phys. \textbf{5} (1988), 191--208.

\bibitem[Bos92]{Bos92} M. D. Boshernitzan, \emph{Billiards and rational periodic directions in polygons}, Amer. Math. Monthly \textbf{99} (1992), 522--529.

\bibitem[DDTY17]{DDTY17} D. Davis, V. Dods, C. Traub, J. Yang, \emph{Geodesics on the regular tetrahedron and the cube}, Discrete Math. \textbf{340} (2017), 3183--3196.

\bibitem[Del22]{Del22} V. Delecroix, \emph{flatsurvey} issue \#22 (2022), \url{https://github.com/flatsurf/flatsurvey/issues/22}.

\bibitem[DR22]{DR22} V. Delecroix, J. R\"uth, sage-flatsurf issue \#141 (2022), \url{https://github.com/flatsurf/sage-flatsurf/issues/141}; and the sage-flatsurf documentation example \emph{Boshernitzan's Conjectures} (2022), \url{https://flatsurf.github.io/sage-flatsurf/examples/boshernitzan_conjecture.html}.

\bibitem[EMZ03]{EMZ03} A. Eskin, H. Masur, A. Zorich, \emph{Moduli spaces of abelian differentials: the principal boundary, counting problems, and the Siegel--Veech constants}, Publ. Math. IH\'ES \textbf{97} (2003), 61--179.

\bibitem[Fuc16]{Fuc16} D. Fuchs, \emph{Geodesics on regular polyhedra with endpoints at the vertices}, Arnold Math. J. \textbf{2} (2016), 201--211.

\bibitem[Joh17]{Joh17} F. Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans. Comput. \textbf{66} (2017), 1281--1292.

\bibitem[Man65]{Man65} H. B. Mann, \emph{On linear relations between roots of unity}, Mathematika \textbf{12} (1965), 107--117.

\bibitem[MW18]{MW18} M. Mirzakhani, A. Wright, \emph{Full rank affine invariant submanifolds}, Duke Math. J. \textbf{167} (2018), 1--40.

\bibitem[SPO]{SPO} J. Boorstein, \emph{Singular perpendicular orbits and complete periodicity in rational triangles}, Hexagon, hexagon:2611.00304 (2026).

\bibitem[Tro23]{Tro23} S. Troubetzkoy, \emph{Vertex to vertex geodesics on Platonic solids}, Amer. Math. Monthly \textbf{130} (2023), 379--382.

\bibitem[VGS92]{VGS92} Ya. B. Vorobets, G. A. Gal'perin, A. M. Stepin, \emph{Periodic billiard trajectories in polygons: generating mechanisms}, Russian Math. Surveys \textbf{47} (1992), no. 3, 5--80.

\end{thebibliography}
\end{document}